\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[hmargin=25mm,vmargin=24mm]{geometry}
\usepackage{enumitem}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={A countable rank formula for smooth images and sharp exceptional sets for Assouad projections}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\cL}{\mathcal L}
\newcommand{\id}{\mathbf 1}
\newcommand{\KL}{D_{\rm KL}}

\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}

\newcommand{\cB}{\mathcal B}

\newcommand{\aff}{\operatorname{aff}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dir}{\operatorname{dir}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\OO}{\mathrm O}

\DeclareMathOperator{\Law}{Law}

\newcommand{\dimA}{\dim_{\rm A}}
\newcommand{\dimH}{\dim_{\rm H}}
\newcommand{\dimP}{\dim_{\rm P}}
\newcommand{\bDim}{\overline{\dim}_{\rm B}}

\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}

\newcommand{\Info}{\mathcal I}
\newcommand{\loc}{\mathrm{loc}}

\hypersetup{pdfauthor={Axel Hu (sponsor)}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries #1\par}
  \vskip 7pt
  {\normalsize Sponsored by \textbf{Axel Hu}\enspace\textperiodcentered\enspace
    30 December 2026\par}
  \vskip 3pt
  {\small\sffamily Research, writing and Lean formalization by OpenAI Codex\par}
  \endgroup\vskip 1.5mm}
\begin{document}
\paperhead{A countable rank formula for smooth images and sharp exceptional sets for Assouad projections}
\begin{abstract}
For any bounded nonempty set in Euclidean space we construct a
countable list of linear subspaces giving a simultaneous lower
bound for the Assouad dimensions of all its linear images. For a
set of Assouad dimension $s$ and $0<u\le\min(s,k)$, the $k$-planes
on which projection gives dimension less than $u$ are covered by
countably many Schubert varieties of codimension
$(\floor{s-u}+1)(k-\ceil{u}+1)$, or there are no such planes.
The Hausdorff and packing bounds are sharp for every choice of
parameters. We also give the closed-threshold formula.
In every ambient dimension the distance set has Assouad dimension
at least $\min(s,1)$, with a corresponding bound for arbitrary
finite graphs. In contrast, every internal pin can fail even
for compact sets of Assouad dimension arbitrarily close to the
ambient dimension.

More generally, we compute almost sure local dimensions under
smooth maps for arbitrary stationary ergodic codings of finite
similarity systems. The answer is a minimum of countably many
projection information rates plus ranks of the derivative.
Neither separation nor a restriction on rotations is required.
For these laws and their independent products, distance from
any prescribed center has exact dimension equal to the point
dimension capped at one.
The main step isolates countably many directions, which in the
presence of rotations are finite families moving with the path.
We compare two nearby projections in the range of resolutions
where their difference first becomes visible. Entropy in that
difference would force a full direction in one of the projections.
\end{abstract}
\begingroup
\setcounter{tocdepth}{1}
\setlength{\parskip}{0pt}
\small
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\endgroup
\clearpage

\section{Results}\label{sec:results}

For $V\in\Gr(k,d)$ write $P_V$ for orthogonal projection onto
$V$. For a linear subspace $L$ we write $\pi_L=I-P_L$ when
projecting \emph{off} $L$, so that the subscript specifies the
kernel. We use $\dimA,\dimH,\dimP$ for Assouad, Hausdorff and
packing dimension. All logarithms have base two.

\begin{theorem}[One list for all linear images]\label{th:list}
Let $\varnothing\ne E\subset\R^d$ be bounded, $s=\dimA E$.
There is a nonempty countable family $\cL$ of linear subspaces
of $\R^d$ such that for every linear map $B$ to a Euclidean
space,
\begin{equation}\label{eq:list}
          \dimA BE\ \ge\
           \min_{L\in\cL}\{(s-\dim L)_++\rank(B|_L)\}.
\end{equation}
One can take the same list regardless of the target dimension.
\end{theorem}

Here $x_+=\max(0,x)$. For $1\le k<d$ put
\[
 \cE_{<u}(E,k)=\{V\in\Gr(k,d):\dimA P_V E<u\}
\]
and similarly use $\cE_{\le u}(E,k)$ for the closed inequality.
For nonnegative integers $p,q$ with $p\le d-k$, $q\le k$ and a
subspace $L$ of dimension $p+k-q$ write
\begin{equation}\label{eq:schubert}
 \Sigma_{p,q}(L)=\{V\in\Gr(k,d):\dim(L\cap V^\perp)\ge p\}.
\end{equation}
This is a Schubert variety of codimension $pq$ in the real
Grassmannian. It is the full Grassmannian when $p q=0$.

\begin{theorem}[Sharp exceptional loci]\label{th:sharp}
Use one of the following rows.
\[
\begin{array}{c|c|cc}
\text{set}&\text{range}&p&q\\ \hline
\cE_{<u}(E,k)&0<u\le\min(s,k)&
 \floor{s-u}+1& k-\ceil{u}+1\\
\cE_{\le u}(E,k)&0\le u\le\min(s,k)&
 \ceil{s-u}& k-\floor{u}
\end{array}
\]
If $p>d-k$ the set is empty. Otherwise it is contained in a
countable union of sets \eqref{eq:schubert}. In particular its
Hausdorff and packing dimensions are at most
\begin{equation}\label{eq:codim}
                            k(d-k)-pq.
\end{equation}
For each feasible row and parameters $d,k,s,u$ there is a
compact $s$-Ahlfors regular example attaining both bounds.
\end{theorem}

At $u=\min(s,k)$ in the strict row the codimension for integer
$s$ is $|s-k|+1$. In the plane the result recovers countability.
In all dimensions the line and hyperplane cases give countable
unions of projective subspaces. For $k=s$ the codimension is
only one even in high dimensions. A $k$-dimensional ball in a
$k$-plane already forces this last value.

\subsection{Distances}

For a bounded nonempty $E$ put $\Delta_y(E)=\{|x-y|:x\in E\}$
and $\Delta(E)=\bigcup_{y\in E}\Delta_y(E)$. We prove in every
dimension
\[
                \dimA\Delta(E)\ge\min(\dimA E,1).
\]
More generally, \cref{th:graph} gives a lower bound for the
joint edge lengths in \emph{any} finite graph, including
simplices. If $\dimP E>0$, one can fix infinitely many anchors
in $E$ which work simultaneously in all finite anchored graphs
with packing dimension as the input exponent
(\cref{th:anchors}). For $0<u\le1$, the internal pins giving
$\dimA\Delta_y(E)<u$ form a set of packing dimension strictly
less than $u$ if nonempty. In particular $\dimP E\ge1$ suffices
for a full internal pin. We compute the sharp dimension bounds
for the external exceptional sets at all thresholds
(\cref{th:external}).

For each $1\le s<d$ there are compact perfect sets of Assouad
dimension $s$ and of any prescribed packing dimension in $(0,1)$
for which every internal pin fails to give full dimension.
In \cref{th:bad} even the union of all lines of rational
direction through zero can be made exceptional at the same time.
These statements concern dimension and do not assert positive
length.

\subsection{Dimensions of smooth images}\label{subsec:main-smooth}

Consider finitely many maps
\[
     f_a(x)=b_a+2^{-\tau_a}O_a x,\qquad
     O_a\in\OO(d),\quad \tau_a>0,\quad a\in\cA .
\]
Let $w=(W_i)_{i\in\Z}$ have an arbitrary stationary ergodic
law $p_0$ on the finite alphabet. Set
\[
 Y_i=\lim_{n\to\infty} f_{W_i}\cdots f_{W_{i+n-1}}(0),\quad
       \mu=\Law(Y_0),\quad \chi=\E\tau_{W_0},\quad
       \cP_i=W_{(-\infty,i)} .
\]
Write $d_{\loc}(\nu,y)$ for the limit of
$\log\nu(B(y,r))/\log r$ as $r\downarrow0$ when it exists,
and $\underline d_{\loc}$ for its lower limit.

A stationary lift attaches a linear subspace $J_i$ to the
stationary path, with the joint law stationary and
$J_i=O_{W_i}J_{i+1}$. Its rank is the dimension of $J_i$,
taken constant. For its law $\lambda$ put
\begin{equation}\label{eq:rate}
               s_\lambda=s_J=
  \frac1\chi I_\lambda(W_0;\pi_{J_0}Y_0\mid\cP_0,J_0).
\end{equation}
Auxiliary randomization of the subspace is allowed. Call an
ergodic lift \emph{strict} if in every joint stationary lift
with its specified marginal and another subspace $H$ of fixed rank,
\begin{equation}\label{eq:strict}
 \begin{aligned}
 H\subsetneq J&\quad\Longrightarrow\quad s_H>s_J,\\
 H\supsetneq J&\quad\Longrightarrow\quad
                         s_H+\dim H>s_J+\dim J .
 \end{aligned}
\end{equation}
Inclusions mean almost sure inclusion. In a strict lift no
proper reduction of the kernel preserves the rate, and no
enlargement costs the whole added rank in lost rate.

\begin{theorem}[Countability and a pointwise formula]\label{th:smooth}
The set $\cJ$ of strict lifts is nonempty and at most countable.
For each $\lambda\in\cJ$ the conditional law of $J_0$ given all
letters is uniform on a finite set $\cD_\lambda(w)$ of constant
cardinality. This set can be read from the past.

For each fixed $C^\infty$ map $F$ on a neighborhood of the
attractor to any Euclidean space, almost surely
\begin{equation}\label{eq:smooth}
 d_{\loc}(F_*\mu,F(Y_0))
     =\min_{\substack{\lambda\in\cJ\\L\in\cD_\lambda(w)}}
                      \{s_\lambda+\rank(DF(Y_0)|_L)\}.
\end{equation}
For $C^1$ maps the lower local dimension is at least the same
minimum. The list does not depend on $F$. The exceptional null
set may depend on $F$.
\end{theorem}

In particular the possible almost sure values of the local
dimensions of all smooth images belong to a single countable
set. They need not be constant. For instance a smooth function
can be constant on an open part of the support and locally
invertible elsewhere. In the absence of rotations each ergodic
lift uses a fixed kernel, so there is a countable deterministic
list and the minimum for linear maps is constant. The more
general setting of \cref{sec:base} also gives this conclusion
for almost every conditional measure of an ergodic dyadic
magnification process. We use precisely that case for
\cref{th:list}.

For a single stationary law, \cref{th:algloci} gives a countable
union of real algebraic sets describing exactly the linear maps
for which lower Hausdorff dimension drops below a fixed threshold.
This also applies to varying all translations with arbitrary
fixed linear parts and a fixed source.

\begin{theorem}[Pins under stationary measures]\label{th:readings}
Let $\nu$ be a measure as in \cref{th:smooth} or any finite
independent product of such measures, with no relation required
between their contraction ratios. Write $s=\dim\nu$ and let
$X$ have law $\nu$. For any fixed smooth map $F$, the local
dimension $d(F)=d_{\loc}(F_*\nu,F(X))$ exists almost surely.
For any fixed point $y$ and any linear $B$, almost surely
\[
  d(|\,\cdot-y|)=\min(s,1),\qquad
  d(B,|\,\cdot-y|)=\min(s,1+d(B)).
\]
In particular the first image is exact dimensional. The first
identity holds also for any strictly convex norm of class $C^1$
off the origin.
\end{theorem}

The distance notation refers to the reading of $X$ and a pair
denotes a joint reading. Sections~\ref{sec:fibres}
and~\ref{sec:products} prove \cref{th:readings} and give exact
formulas for radial projections and scalar real analytic maps.
For example the ordinary product of independent positive-dimensional
real variables from these systems has dimension equal to the
sum of the dimensions capped at one.

\subsection{Background and strategy}

Local entropy averages of projections were developed by Hochman
and Shmerkin~\cite{HS}. For exact dimensionality of stationary
codings and the role of projection entropy see Feng and Hu~\cite{FH}.
Algom and Shmerkin~\cite{AS} give rotation criteria for dimension
preservation of projections of self-similar measures.
Wu~\cite[Theorems 1.5 and 1.7]{Wu} proves countability for
exceptional projections of planar ergodic CP-distributions and for
planar Assouad projections. For passing to weak tangents in
Assouad projection problems see Fraser~\cite{Tangent}. Selmi~\cite{Selmi}
computes the obstruction from sets with relative interior in a
subspace and disproves the proposed higher-dimensional bound in
Fraser's Question 17.8.1. See also Fraser~\cite{BL} on dimension
inequalities for families of projections.

Fraser~\cite[Conjecture 2.2 and Theorem 2.5]{Tangent} discusses
the Assouad distance problem and the transfer from compact
sets. His nonlinear projection theorem~\cite{Nonlinear}
gives the planar distance bound and estimates on exceptional
pins. Shmerkin and Wang~\cite[Corollary 8.1]{SW} prove the
full conclusion for the ordinary distance set when $s\ge d/2$.
The single edge in \cref{th:graph} implies the bound asked for
in Fraser's Question 17.9.1~\cite{Open}, and \cref{th:bad} gives
a negative answer to his planar Question 17.9.3.
In the self-similar setting, B\'ar\'any~\cite[Theorem 1.2]{Bar}
obtains full pinned distance dimension for homothetic
self-similar sets of dimension greater than one in $\R^3$.
Here we use the pointwise formula first for conditional
measures, and then for configurations sampled independently
from a common limiting measure.

\paragraph{Relation to working manuscripts.}
Two earlier private drafts from this project are
\emph{Exceptional projections and pinned distances for Assouad
dimension} and \emph{Countably many observations for analytic
contractions and similarities}. The first already contains
the strict-threshold projection bound, the Euclidean single-edge
bound, the existence of an internal pin at the packing threshold
and examples with no full internal pin. The second studies
varying systems and their observation $\sigma$-algebras.
Here the central formula concerns individual smooth readings
at a fixed law, with moving subspaces and arbitrary rotations.
We give the proofs independently, including the closed-threshold
bound, the graph and simultaneous anchor results and the sharp
external pin estimates.

\paragraph{Strategy.}
Our first step gives a strict lift explaining the information
rate of any ergodic lift by a rank identity. The central issue is
why there are at most countably many strict lifts. A pair of very
nearby kernels gives two readings $z,z'=z+2^{-N}x$, with $x$
measuring coordinates transverse to the information already in
$z$. If the two rates are close, then each reading has very little
new information about the coarse part of $x$ after level $N$.
We test this simultaneously over a linear interval of finer
resolutions. A genuine separation of two conditional values of
$x$ would force a local distribution to admit an approximate
translation coupling with itself. A one-step estimate then
charges a whole dimension along that translation. The second
inequality of \eqref{eq:strict} forbids this, while the first
requires information in $x$. These two uses of strictness concern
different directions and different scales.

We prove the countability assertion first, then the pointwise
formula and finally the Assouad theorems including the sharp
examples. The proof takes place in discrete magnification time.

\section{Information and invariant subspaces}\label{sec:base}

\subsection{A state that can be updated from the next letter}

For the main proof allow an extra stationary state $S_i$ in a compact
metric space $\cK$. The base law $p_0$ of
$\omega=((W_i,S_i))_{i\in\Z}$ on
$\Omega=(\cA\times\cK)^\Z$ is ergodic for the shift $\sigma$.
Write
\[
             \cP_i=\sigma(W_j:j<i,\ S_j:j\le i),\qquad
             \cP=\cP_0,\qquad h=H(W_0\mid\cP).
\]
In this display $\sigma(\cdot)$ denotes generation of a sigma
field. Assume
\begin{equation}\label{eq:state}
                       \cP_{i+1}=\cP_i\vee\sigma(W_i)
                              \quad\text{modulo null sets}.
\end{equation}
Thus the next state can be updated from the available history and
the next letter. A constant state recovers the setting of
\cref{th:smooth}. With general states $h$ may be smaller than the
entropy rate of the unmarked letter process. No bound for the
mutual information between a word and a remote future given the
state is assumed. We allow the translations $b_a$ to depend
continuously on the current state $S_i$. The other parameters
remain functions of the letter. In a composition each translation
is evaluated at the corresponding state, so the prefix map is
known from the initial history and the prefix letters by
\eqref{eq:state}. No continuity of the state update is required.

Write $A_l=W_{[0,l)}$, $T_l=\sum_{i<l,\ i\ge0}\tau_{W_i}$,
$O_{A_l}=O_{W_0}\cdots O_{W_{l-1}}$, $Y=Y_0$.
All points $Y_i$ are bounded and continuous in the marked path,
by uniform contraction and compactness.
The shift of the entire base together with a single subspace at
time zero is the homeomorphism
\[
        (\omega,J_0)\longmapsto(\sigma\omega,O_{W_0}^{-1}J_0)
                  \quad\text{on}\quad\Omega\times\Gr(j,d).
\]
Invariant lifts with the fixed base law form a compact space.
This applies to several subspaces transported together, with
closed incidence or fixed marginal requirements. As usual we
often omit the time zero subscript. We work with regular conditional
laws, and use conditional entropies of discrete variables averaged
over the conditioning data.

\begin{lemma}[The given past suffices]\label{lem:kernel}
For any stationary lift, including a tuple of subspaces, the
conditional law of the tuple given the entire base is already a
function of $\cP$. In particular the full future conditional on
$\cP$ and the tuple is the original future kernel given $\cP$.
\end{lemma}
\begin{proof}
View the tuple of orthogonal projectors at time $i$ as a vector
$B_i$ in a Euclidean space. For $i\ge0$ the transformation
carrying $B_i$ to $B_0$ is orthogonal and $\cP_i$-measurable.
For every positive integer $a$,
\[
 \norm{\E(B_0^{\otimes a}\mid\cP_i)}_{L^2}
 =\norm{\E(B_i^{\otimes a}\mid\cP_i)}_{L^2}
 =\norm{\E(B_0^{\otimes a}\mid\cP)}_{L^2}.
\]
The nested conditional expectations are equal since their norms
are equal. Take their martingale limit. Polynomial moments
determine the conditional law on the compact tuple space.
\end{proof}

We use \eqref{eq:rate} with the enlarged $\cP$ throughout.
For any tuple containing $J$, all its other coordinates may
be supplied as additional conditioning in \eqref{eq:rate} by
{\hyperref[lem:kernel]{Lemma~\ref*{lem:kernel}}}. At the $i$th step, given $A_i$ and $J$,
the observations $\pi_J Y$ and $\pi_{J_i}Y_i$ determine each
other since
\begin{equation}\label{eq:transport}
 \pi_J Y=\pi_J f_{A_i}(0)+2^{-T_i}O_{A_i}\pi_{J_i}Y_i .
\end{equation}
Thus the chain rule, \eqref{eq:state} and stationarity give
\begin{equation}\label{eq:exact}
 \begin{split}
 I(A_l;\pi_JY\mid\cP,J)&=l\chi s_J,\\
 H(A_l\mid\cP,J,\pi_JY)&=l(h-\chi s_J).
 \end{split}
\end{equation}
On the full base conditioned on $\cP$ and $J$, the conditional
future rule uses only $\cP$. Consequently $s_J$ is the integral
of a fixed bounded measurable function of the past and $J$,
given by the information of the one-letter experiment in the
original future kernel divided by $\chi$. One may use increasing
dyadic observation fields for measurability. This proves affinity
under ergodic decomposition since every ergodic component projects
to $p_0$ almost surely.

\subsection{Grids and log loss}

Write $[x]_m$ for a half-open cube of side $2^{-m}$ containing
$x$ in the ambient coordinates. All offsets, if random, are given
as data. A nested grid uses the same offset in ambient units at
every level. A label known up to a list of at most $C$ possibilities
has remaining entropy at most $\log C$. We use this also for
rotated cells, for translations, and for similarities between
spaces of different locations but the same dimension. In
particular a bounded ball of radius a fixed multiple of the grid
mesh meets only a bounded number of cells.

For a discrete random variable $D$ let
$\Info(D\mid B)=-\log \PP(D\mid B)$ evaluated at its sampled
value. Any conditional subprobability code $q$ obeys
\begin{equation}\label{eq:coding}
             \PP\{\Info(D\mid B)>-\log q(D\mid B)+t\}\le2^{-t}
\end{equation}
by summation. Expected information is at most expected code cost
by nonnegativity of relative entropy. We will use finite-past
predictors for a single letter. These assign a probability vector
to a finite window of the history through the current state, the
current kernel, and its projected point. They are continuous in
these data with all probabilities bounded away from zero. Their
infimum expected log loss under a lift equals
$H(W_0\mid\cP,J,\pi_JY)$. Indeed finite windows exhaust $\cP$.
For a fixed window mix the optimal measurable predictor slightly
with the uniform law, approximate in $L^1$ by continuous functions
on the compact input region, clip and renormalize. We may take a
single countable collection of predictors for every lifted law by
uniform approximation, allowing all window lengths and probability
floors tending to zero. The point coordinate may be clipped to a
ball of fixed larger radius throughout.

In particular $s_J$ is lower semicontinuous as a function of the
stationary lifted law. It is $h/\chi$ minus the infimum of these
continuous expected losses divided by $\chi$. Thus for each
strict lift $\lambda$ there are constants $\delta_-,\delta_+>0$
such that, for joint stationary lifts as in \eqref{eq:strict},
\begin{equation}\label{eq:margins}
 \begin{aligned}
 H\subsetneq J &\ \Longrightarrow\ s_H\ge s_J+\delta_-,\\
 H\supsetneq J &\ \Longrightarrow\
                  s_H\ge s_J-(\dim H-\dim J)+\delta_+ .
 \end{aligned}
\end{equation}
For each allowed rank minimize on a compact set, omitting empty
sets, and then use the finiteness of the ranks.

\subsection{Projection rates at finite scales}\label{subsec:rates}

\begin{lemma}\label{lem:rate}
Under any stationary lift,
\[
                     H([\pi_JY]_m\mid\cP,J)=m s_J+o(m).
\]
For an ergodic lift the corresponding realized information
divided by $m$ tends to $s_J$ almost surely. This includes
conditional laws given past and direction.
\end{lemma}
\begin{proof}
We give a pointwise proof for an ergodic lift. In
\eqref{eq:exact} the realized word informations, with and without
the exact projected point in the conditioning, are sums of
integrable stationary one-letter informations. This follows by
\eqref{eq:state} and~\eqref{eq:transport}. Their almost sure rates are
$h-\chi s_J$ and $h$, respectively.

Let $Z=[\pi_JY]_m$. Take $l=\ceil{(1+\eta)m/\chi}$ for
$\eta>0$. Almost surely $T_l\ge m$ eventually. Given $A_l$
the possible cell list is then bounded, so its realized
conditional information is $o(m)$ almost surely by
\eqref{eq:coding} and Borel--Cantelli. Also
\[
 \Info(A_l\mid\cP,J,Z)
      \ge\Info(A_l\mid\cP,J,\pi_JY)-o(m)
\]
almost surely by using the coarser predictor as a code for
the finer conditioning in \eqref{eq:coding}. The chain rule
for realized information gives an upper limit of at most
$(1+\eta)s_J$.

For the lower bound take $l=\floor{(1-\eta)m/\chi}$.
At each $i<l$ a predictor as above can be run from
$\cP,J,Z,A_i$. Indeed $T_l\le(1-\eta/2)m$ eventually almost
surely, so by \eqref{eq:transport} the error in its point input
is uniformly $O(2^{-\eta m/2})$. On unavailable data one can
use arbitrary measurable defaults, also on hypothetical histories
of probability zero. Multiplying the one-letter probabilities
gives a conditional code for $A_l$. Its mean log loss per
letter along the sample tends to the stationary expected log
loss of the predictor by uniform continuity and ergodicity.
Use \eqref{eq:coding}, followed by the countable infimum and
\[
 \Info(Z\mid\cP,J)\ge
      \Info(A_l\mid\cP,J)-\Info(A_l\mid\cP,J,Z).
\]
The lower limit is at least $(1-\eta)s_J$. Take $\eta$ to zero.
A cell label has at most $C2^{dm}$ values, so its conditional
information above $dm+b$ has probability at most $C2^{-b}$.
This gives convergence of expectations. For a nonergodic lift
the conditional cell law still uses the same past kernel in
almost every ergodic component. Apply bounded convergence to
the normalized entropies of the components, and affinity.
\end{proof}

In particular $s_H\le s_J$ when $J\subset H$ in a joint lift.
More generally, for a joint lift with $\rank(\pi_S|_J)$ constant,
\begin{equation}\label{eq:rank-upper}
                    s_S\le s_J+\rank(\pi_S|_J).
\end{equation}
Given the data and the cell of $\pi_J Y$, the cell of $\pi_S Y$
is in a bounded tube of mesh thickness parallel to $\pi_S J$,
so it takes at most $C2^{m\rank(\pi_S|_J)}$ values. Apply
Lemmas~\ref{lem:kernel} and~\ref{lem:rate}.

\begin{proposition}[Finding a strict lift]\label{prop:strict}
Given any ergodic lift $S$, there is a joint ergodic lift with
a strict $J$ such that
\begin{equation}\label{eq:witness}
                       s_S=s_J+\rank(\pi_S|_J).
\end{equation}
\end{proposition}
\begin{proof}
Among stationary extensions $U\supseteq S$ of constant rank with
$s_U=s_S-(\dim U-\dim S)$ choose a largest rank. Then among
$J\subseteq U$ with $s_J=s_U$ choose a smallest rank. At
each stage take an ergodic component retaining the preceding
marginal law. Equality is preserved almost surely by affinity
and the respective bounds \eqref{eq:rank-upper} and monotonicity.
The trivial choices $S,U$ at the two stages ensure existence.

A strict reduction of $J$ with unchanged rate could be joined
to this triple conditionally independently over the full base
and $J$, contradicting minimality. For a strict enlargement
$H\supsetneq J$ join in the same way. Such joins are stationary
by invertibility and equivariance of the conditional kernels.
One can pass to ergodic components to fix intersection ranks.
If $H+U=U$, then $s_H\ge s_U=s_J$. Otherwise maximality of
the first rank gives
\[
 s_H\ge s_{H+U}>s_U-(\dim(H+U)-\dim U)
                    \ge s_J-(\dim H-\dim J).
\]
This proves strictness, including for a nonergodic proposed
extension by integrating strict inequalities on its joined
components. Finally $\rank(\pi_S|_J)\le\dim U-\dim S$, and
the reverse inequality follows from \eqref{eq:rank-upper}.
\end{proof}

\section{Two bounds for directions chosen from the data}\label{sec:adaptive}

We specify the sampling estimate since the choices of directions
in the proof will depend on both the observed coarse cells and
independent conditional samples. Let $\lambda$ be a fixed ergodic
lift with subspace $J$ and let $t=s_J$. Consider a resolution
$m\to\infty$ and a law $q_m$ of $(\omega,J,E)$, where $E$ is
extra data. We transport $J$ along the path by the same rotations.
We use two versions of the available history $\cB_i$:
\[
\begin{array}{c|c|c}
 & \cB_i & \text{mean one-letter entropy }h_* \text{ under }\lambda\\ \hline
 \text{ordinary}&(\cP_i,J_i)& h\\
 \text{relative}&(\cP_i,J_i,\pi_{J_i}Y_i)& h-\chi t .
\end{array}
\]
In either row, $\cB_i$ and $W_i$ together give exactly the data
$\cB_{i+1}$. This follows from \eqref{eq:state},
\eqref{eq:transport} and invertibility of the rotations. Let $K_i$ be the original conditional probability
vector for $W_i$ given $\cB_i$. Use consistent versions on the
sampled paths. Write $\sigma^i(\omega,J)$ for the transported pair.

\begin{lemma}[Adaptive estimate]\label{lem:adaptive}
Suppose the $(\omega,J)$ marginal of $q_m$ is bounded by
$C\lambda$ with $C$ independent of $m$ and for each fixed $b>0$
\begin{equation}\label{eq:KL}
 \sum_{0\le i<bm}\E_{q_m}
    \KL\big(q_m(W_i\mid\cB_i,E)\,\big\|\,K_i\big)=o(m).
\end{equation}
Let $H_0$ of fixed rank be determined by $\cB_0,E$ and put
$H_i=O_{A_i}^{-1}H_0$. Take a weak limit $\gamma$ of the laws
of $(\sigma^i(\omega,J),H_i)$ averaged over
$0\le i<\floor{m/\chi}$. It is stationary with $(\omega,J)$
marginal $\lambda$. Along the corresponding subsequence
\begin{equation}\label{eq:adaptive}
 \liminf_m\frac{H_{q_m}([\pi_{H_0}Y]_m\mid\cB_0,E)}m
 \ \ge\
 \begin{cases}
   s_H(\gamma)&\text{in the ordinary case},\\
   s_H(\gamma)-t&\text{in the relative case}.
 \end{cases}
\end{equation}
Here $s_H(\gamma)$ is \eqref{eq:rate} for the $H$ marginal of
$\gamma$. Either containment $H_0\subseteq J$ or $H_0\supseteq J$
passes to the limit. In the relative case we will take $H_0\subset J$.
\end{lemma}

\begin{proof}
Write $a_m=\floor{m/\chi}$ and $D=[\pi_{H_0}Y]_m$. Invariance is
a telescoping identity for continuous tests, and the marginal
conclusion follows from ergodicity and the bounded density.
Containments are closed. Bound the entropy by its mutual
information with $A_{a_m}$ from below. In the chain expansion,
\[
 \frac1{a_m}\sum_{i<a_m}H_{q_m}(W_i\mid\cB_i,E)=h_*+o(1)
\]
by Pinsker's inequality, uniform continuity of finite entropy,
\eqref{eq:KL}, and the ergodic theorem under the density bound
applied to the entropy of $K_i$.

For the subtracted terms $H_{q_m}(W_i\mid\cB_i,E,D)$ run a
continuous predictor for the $H$-observation with a finite base
history as in \cref{sec:base}. The supplied history and $E$ give
$H_i$, and \eqref{eq:transport} for $H$ gives the projected point
up to $O(2^{-\eta m/2})$ whenever $T_i\le(1-\eta/2)m$. For
$i<(1-\eta)a_m$ the probability of failure is $o(1)$ uniformly,
by the time limit and monotonicity. Use uniform probabilities
on failure and the last fraction $\eta$ of terms. Since
predictors have bounded log loss, the limiting upper bound on
the average subtracted entropy is the expected loss of the
exact-input predictor under $\gamma$ plus $O(\eta)$. Send
$\eta$ to zero for each predictor and take the infimum. This
gives $h-\chi s_H(\gamma)$ in either row. In the relative row
we used the exact $J$-observation for the first term but need
not use it to improve this last upper bound. Subtract and use
$a_m/m\to1/\chi$.
\end{proof}

\begin{remark}[Empirical version]\label{rem:empirical}
The density bound in {\hyperref[lem:adaptive]{Lemma~\ref*{lem:adaptive}}} is used only for three
conclusions:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item the averaged $(\omega,J)$ marginals converge weakly to
$\lambda$,
\item the mean of the entropies of $K_i$ along that average
converges to $h_*$,
\item $q_m\{T_{\floor{(1-\eta)a_m}}>(1-\eta/2)m\}\to0$ for
fixed $0<\eta<1$.
\end{enumerate}
These three conditions suffice in its place, provided the
history updates hold along the sampled paths. This form
also treats sampling under a fixed typical initial history.
\end{remark}

\subsection{Accounting at a cut}\label{subsec:account}

The sum in \eqref{eq:KL} through a finite length is the mean
relative entropy of the corresponding conditional word law
given $\cB_0,E$ from the original kernel given $\cB_0$.
Equivalently one can work one letter at a time using
\eqref{eq:state} and~\eqref{eq:transport}. We spell out the following rules.
\begin{enumerate}[leftmargin=2em,label=(\alph*)]
\item A tuple of other subspaces from a joint stationary lift,
given at time zero, has zero cost in either row. This follows
from {\hyperref[lem:kernel]{Lemma~\ref*{lem:kernel}}}, also after conditioning the same future
kernel on the exact $J$-observation.
\item Giving a label with at most $C_0$ choices after the
current data adds at most $\log C_0$ bits to the sum, by the
chain rule. Further samples drawn independently of the trajectory
conditional on the data already given add no cost. Independent
random offsets may always be supplied.
\item Revealing an event costs at most one bit in the sum.
Retaining just that event gives a bound obtained by dividing
the total so far, including the one bit, by its probability.
Indeed the average of the two conditional divergences equals
the original one plus conditional information in the event.
In particular \eqref{eq:KL} survives retention of a fraction
bounded away from zero. When branches use the same reference
kernel, the branch may be given and the costs averaged.
\end{enumerate}
For a stopping length $b$ determined by first crossing a
specified time, the branch $b=j$ is known from $\cP_j$ and
the time specification. At that deterministic shifted origin,
conditioning on this branch preserves the true conditional
future rule. This observation will be used before adding the
bounded lists in (b). Domination of the shifted marginal is a
separate issue, checked by a multiplicity bound below.

\section{A local translation test}\label{sec:couple}

We record the part of the proof which converts a near equality
of two observations into a dimension cost. All auxiliary
directions in this section are actual Euclidean directions.

\subsection{Changing conditioning in total variation}

Let $\Delta(D,U\mid C)$ denote the mean distance in total
variation between the conditional joint law and the product of
the two conditional marginals. Equivalently this is the distance
of the full law of $(C,D,U)$ from the law obtained by resampling
$D,U$ independently given $C$, leaving the $C$ marginal unchanged.
We use the supremum over events convention.
\begin{lemma}\label{lem:tv}
If two full laws have distance at most $\epsilon$, their
$\Delta$ values differ by at most $4\epsilon$. Adjoining to $C$
a function of $C,U$ increases $\Delta$ by at most a factor two.
\end{lemma}
\begin{proof}
The two laws after conditional independent resampling have
distance at most $3\epsilon$. First change the joint $(C,D)$
law keeping the old $U$ kernel at cost at most $\epsilon$.
The mean change in the $U$ kernel against the new $C$ marginal
is at most $2\epsilon$, by comparing the two $(C,U)$ marginals
and first aligning their $C$ laws. The first assertion follows
by the triangle inequality. For the second write $\Delta$ as the mean total variation
distance from $\Law(D\mid C,U)$ to $\Law(D\mid C)$. After
adjoining a function $g(C,U)$ the first kernel is unchanged.
The mean distance from $\Law(D\mid C,g)$ to $\Law(D\mid C)$
is at most the original $\Delta$, by conditional averaging.
Apply the triangle inequality.
\end{proof}
All applications of coupling may use ordinary maximal couplings
of discrete labels, followed by sampling from regular conditional
laws. In particular these choices can be made measurably in the
conditioning variables. We retain linear dependence on the
error probability in {\hyperref[lem:tv]{Lemma~\ref*{lem:tv}}}.

\subsection{The mass in a maximal bin}

\begin{lemma}\label{lem:bin}
Let $(P,I)$ and $(P',I')$ have the same discrete law, with $I,I'$
integer valued. If $P=P'$ and $I'>I$ except on an event of
probability at most $\rho$, then
\begin{equation}\label{eq:bin}
             \sum_p\max_j\PP(P=p,I=j)\le\rho,\qquad
                        H(I\mid P)\ge-\log\rho .
\end{equation}
\end{lemma}
\begin{proof}
For each $p$ choose a maximizing height $a(p)$. Pointwise
\[
 \id_{\{I=a(P)\}}\le
 \id_{\{I'>a(P')\}}-\id_{\{I>a(P)\}}
                         +\id_{\{P\ne P'\text{ or }I'\le I\}} .
\]
Indeed on a good step the threshold indicator cannot drop and
it rises from the chosen bin. A drop on a bad step requires a
start strictly above the chosen bin. Take expectations. Bound
each conditional entropy below by the negative log of the
largest conditional mass and use Jensen's inequality. A uniform
interval of consecutive integers with a cyclic increment and
constant $P$ attains both bounds.
\end{proof}

\subsection{A criterion using a new cut}\label{subsec:criterion}

Consider a sequence of experiments indexed by an integer
$K\to\infty$. There is an observed vector $z\in\R^d$ and data
$C$ specifying a nonnegative integer level $a$, a grid offset and a linear
space $D$. Write $\nu=\Law(z\mid C)$. There are auxiliary labels
$R$ sampled independently of the original trajectory conditional
on $C$. Let $u=u(C,R)$ take values in $D$. We may use further
independent grid offsets. A retained fraction is an event of
probability bounded below, determined by $C,R$ and these offsets.
Write $\E_*$ for the normalized expectation on such a fraction.

\begin{lemma}[Translation cost]\label{lem:motion}
Suppose for a fixed $t\ge0$ and $\delta>0$ that
\begin{align}
 \E H_\nu([z]_a)&\le tK+o(K),\label{eq:allmass}\\
 \E_* H_\nu([z]_a)&\ge tK-o(K),\label{eq:keptmass}\\
 \E_* H_\nu([\pi_{\R e}z]_a)&\ge(t-1+\delta)K-o(K)
                                                      \label{eq:othermass}
\end{align}
where the lower bounds hold along every subsequence and retained
fraction, and the last one for unit vectors $e\in D$ determined
by the retained data. The transverse grid in
\eqref{eq:othermass} may have a fresh independent uniform offset.
Given $C,R$ suppose there is a coupling of $z_1,z_2$, both of
law $\nu$, with
\begin{equation}\label{eq:success}
 |z_2-z_1-u|\le C_0\,2^{-a-2K}
\end{equation}
except with failure probability of mean at most $C_0\,2^{-K}$.
Then for every fixed $c>0$,
$\PP\{|u|\ge c\,2^{-a}\}\to0$.
\end{lemma}
\begin{proof}
Suppose the event has probability at least $\theta>0$ along a
subsequence and retain it. Put $e=u/|u|$, let $P$ be the
level-$a$ cell of $\pi_{\R e}z_1$ with fresh independent uniform
offset, and let $I$ be the bin of $\langle e,z_1\rangle$ of
width $c\,2^{-a}/4$. Use the same grids for $z_2$ to give
$P',I'$. For large $K$, \eqref{eq:success} implies $I'>I$
and gives a transverse displacement at most $C_0\,2^{-a-2K}$.
Thus the additional probability of changing the transverse cell
on success, averaged over the offset independent of the coupling,
is $O(2^{-2K})$. Applying {\hyperref[lem:bin]{Lemma~\ref*{lem:bin}}} at each fixed choice of
data and offset and then Jensen gives
\[
                   \E_* H_\nu(I\mid P)\ge K-O_\theta(1).
\]
The joint labels are determined by $[z_1]_a$ up to a list of
bounded size depending on $d,c$. By \eqref{eq:othermass},
$\E_* H_\nu([z]_a)\ge(t+\delta)K-o(K)$. If the complementary
fraction is bounded away from zero use \eqref{eq:keptmass}
there. If it tends to zero, nonnegativity suffices. Passing
to a subsequence for its mass yields a contradiction to
\eqref{eq:allmass} in either case.
\end{proof}

Here is the way we verify the two lower bounds. Recenter the
original trajectory, rather than either artificially coupled
sample, at a cut where
\begin{equation}\label{eq:restart}
          z=b+2^{-a+K+\xi}O\pi_{J_*}Y_*,
       \qquad D=O J_*^\perp,\qquad |\xi|\le C_1 .
\end{equation}
The star denotes the new time, and $O$ is orthogonal. Give the
new past and new kernel together with all the labels and offsets,
including the position of the cut. Suppose $b,\xi,O$ are known
from these data, and the ordinary row of {\hyperref[lem:adaptive]{Lemma~\ref*{lem:adaptive}}}
applies at resolution $K$ after retention, with limiting
$(\omega,J)$ law a fixed ergodic lift satisfying the second
margin of \eqref{eq:margins}. Then
\eqref{eq:keptmass} and \eqref{eq:othermass} hold with
$t=s_J$ and $\delta=\delta_+$. In fact, before supplying the
additional past and kernel, the original observation still has
law $\nu$ given $C,R$ and the offsets. Additional data only
reduce entropy. The cell in \eqref{eq:keptmass} now corresponds
up to bounded lists to $[\pi_{J_*}Y_*]_K$. The transverse cell
corresponds to $[\pi_{H_*}Y_*]_K$, where
$H_*=J_*\oplus\R O^{-1}e$. Containment passes to every limiting
lift, so the adaptive bounds give the two claims. The use of the
original trajectory in this verification allows the direction to
depend on both auxiliary samples.

\section{Two close projections}\label{sec:isolation}

\subsection{The separation statement}

Fix a strict ergodic lift $J$ of rank $j$, $s_J=t$. The only
lifts at ranks $0,d$ have fixed subspace, so suppose $0<j<d$.
We show that the following situation is impossible along a
sequence of integers $N\to\infty$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item We have a joint stationary lift of $J,J'$ of the same rank,
with the given $J$ marginal, and $s_{J'}\to t$.
\item The largest principal angle between them has tangent in
$[2^{-N},2^{-N+1}]$ almost surely.
\end{enumerate}
The second marginal may vary. We use no uniform convergence
assertion for its information rates at finite scales.

Put $z=\pi_JY$ and choose the following coordinates for the other
observation:
\begin{equation}\label{eq:nearby}
 z'=z+2^{-N}x,\quad x=M P_JY,\qquad
 M=2^N(\pi_{J'}|_{J^\perp})^{-1}\pi_{J'}|_J .
\end{equation}
The inverse maps $(J')^\perp$ to $J^\perp$. In principal angle
coordinates the singular values of the unscaled product are the
tangents of the nonzero angles, with zeros on the common
directions in $J$. This follows by taking orthonormal principal
vectors in the two spaces and using a rotation in each principal
two-plane. Thus $1\le\norm M_{\rm op}\le2$, all three variables
belong to $J^\perp$, and $z'$ is equivalent to the exact
$\pi_{J'}Y$ given the subspaces. Use independent random offsets
uniform on $[0,1)^d$ for the two nested output grids. Put
$P=(\cP,J,J',\text{offsets})$, $D_i=[x]_i$ with a fixed nested
grid, and $L=\floor{N/2}$.

\begin{lemma}\label{lem:far}
Under (i) and (ii),
\begin{equation}\label{eq:far}
 I(D_L;z\mid P,[z]_N)+I(D_L;z'\mid P,[z']_N)=o(N),
 \qquad
 H(D_L\mid P,z)\ge\delta_- L-o(L).
\end{equation}
\end{lemma}
\begin{proof}
Take $A=A_{\floor{N/\chi}}$. Given $P,A$ all three cells
$D_L,[z]_N,[z']_N$ have entropy $o(N)$, by boundedness and the
$L^1$ time estimate. The two level-$N$ output cells determine
each other up to bounded choices by \eqref{eq:nearby}. Thus both
have entropy $tN+o(N)$ given $P$, by Lemmas~\ref{lem:rate} and~\ref{lem:kernel}
applied only to the fixed first lift. Their exact observations
have information about $A$ given $P$ equal to
$\chi\floor{N/\chi}$ times $t,s_{J'}$ respectively by
\eqref{eq:exact}. Subtract the cell informations and add
$H(D_L\mid P,A)$ for the first assertion.

Choose a unit right singular vector $e\in J$ for the largest
singular value of $M$, measurably in $J,J'$. The label $D_L$
specifies $\langle Y,e\rangle$ to $O(2^{-L})$, by taking the
corresponding left singular coordinate. Given $P,z$ this
specifies the cell $[\pi_{J\cap e^\perp}Y]_L$ to boundedly
many possibilities. Use the relative row of {\hyperref[lem:adaptive]{Lemma~\ref*{lem:adaptive}}}
with $m=L$ and extra data $J'$ and the offsets. The cost in
\eqref{eq:KL} is zero by {\hyperref[lem:kernel]{Lemma~\ref*{lem:kernel}}} and the first rule
of \cref{subsec:account}. All limiting lifts have a proper
subspace of the fixed $J$ lift. The first margin of
\eqref{eq:margins} gives the second assertion.
\end{proof}

\subsection{The window where the two readings differ}

Fix $K\ge1$, put $l=3K$, and take $i$ uniform in
$\{3K,\ldots,L-l\}$ independently. We take $N$ large at fixed
$K$ before allowing $K$ to grow. Write
\[
 \begin{gathered}
 a=N+i,\qquad B=[z]_{a-K},\qquad B'=[z']_{a-2K},\\
 D^+=D_{i+l},\qquad Z^+=[z]_{a+l},\qquad (Z')^+=[z']_{a+l},\\
 C=(P,i,D_i,B),\qquad \nu=\Law(z\mid C).
 \end{gathered}
\]
The following estimates are averaged over $i$:
\begin{align}
 \Delta(D^+,Z^+\mid C)&=o_N(1),\label{eq:left}\\
 \Delta(D^+,(Z')^+\mid C)&=o_N(1)+O(2^{-K}).\label{eq:right}
\end{align}
Indeed for deterministic $i$,
\[
 I(D^+; Z^+\mid P,D_i,B)\le I(D_L;Z^+\mid P,B),
\]
with the same inequality for the primed labels using $B'$.
Summing the right sides over $i$, each one-level output
information in \eqref{eq:far} occurs at most $2K+l$ times.
Use Pinsker's inequality and average. This gives \eqref{eq:left}
and the analogue of \eqref{eq:right} conditioned with $B'$.

To pass from $B'$ to $B$ predict $B$ from $D_i,(Z')^+$ and the
offsets using \eqref{eq:nearby}. The position estimate has error
$O(2^{-a})$ and does not use the offset of $z$. The probability
of a wrong input bin for $z$ is $O(2^{-K})$. Adjoin the prediction
to the conditioning with $B'$ by {\hyperref[lem:tv]{Lemma~\ref*{lem:tv}}}, then replace the
prediction by $B$. Next predict $B'$ from $B,D_i$ using position
error $O(2^{-a+K})$, hence failure probability $O(2^{-K})$
using the other independent offset. Replace $B'$ by this redundant
prediction. Another application of {\hyperref[lem:tv]{Lemma~\ref*{lem:tv}}} proves
\eqref{eq:right}. All constants in the boundary errors are
independent of $K,N$. We computed the unconditional error
probabilities before applying the total variation comparison.

Given $C$, take two independent samples $D^+_1,D^+_2$ of $D^+$,
independent of the original trajectory conditional on $C$. Choose
representatives $x_1,x_2$ by projecting the two fine cell centers
to $J^\perp$. Put
\begin{equation}\label{eq:latent}
                       u=2^{-N}(x_1-x_2).
\end{equation}
Given these labels and $C$, there is a coupling of $z_1,z_2$
both with law $\nu$ satisfying
\begin{equation}\label{eq:latent-motion}
             |z_2-z_1-u|\le C_0\,2^{-a-l}
\end{equation}
except with failure probability of mean $o_N(1)+O(2^{-K})$.
Indeed, for each fine label use the actual joint law of the
two observations conditional on $C$ and that label. Couple the
two second observations through a common fine cell distributed
as $(Z')^+$ given $C$. By \eqref{eq:right} the two failures
have the required mean bound. Couple each of the first observations
to its own $\nu$ sample through the level-$(a+l)$ cell, using
\eqref{eq:left}. Glue these couplings on the shared marginals.
On success \eqref{eq:nearby} gives \eqref{eq:latent-motion}
because $x$ for either fine label differs from its representative
by $O(2^{-i-l})$.

\subsection{Costs at the later observation}

We check {\hyperref[lem:motion]{Lemma~\ref*{lem:motion}}} in the indicated order of limits.
The unconditional upper bound follows by forgetting $D_i$:
\begin{equation}\label{eq:allt}
       \E H_\nu([z]_a)\le H([z]_a\mid P,i,B)
                              =tK+o_N(1)
\end{equation}
for fixed $K$. In fact the right entropy is the average increase
of $H([z]_a\mid P)$ from level $a-K$ to $a$ for this interval
of indices. Telescope, using {\hyperref[lem:rate]{Lemma~\ref*{lem:rate}}} for the fixed $J$
at the two ends and the bounded one-level increments. The extra
$J'$ does not change the law given the first past and direction.

Stop at $b$ the first length with $T_b\ge a-K$.
Equation \eqref{eq:transport} gives \eqref{eq:restart} with
$D=J^\perp$, $J_*=J_b$, $Y_*=Y_b$, $O=O_{A_b}$, and
$-\max_c\tau_c\le\xi\le0$. Give the branch $i,b$, the new
past and both directions at the new cut, and the offsets.
This also specifies the initial directions, since the intervening
letters are now known. We check the requirements at resolution
$K$ on the original trajectory, allowing retention of any
positive fraction determined by $C$, the two auxiliary labels
and independent offsets.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Before retention the shifted $(\omega,J)$ law is bounded
by a constant times its fixed ergodic law. For any nonnegative
test, sum over $i,b$. Each fixed $b=O(N)$ occurs for at most
$1+\ceil{\max_c\tau_c}$ indices $i$ on each path. After using
this multiplicity, sum over $b$ by stationarity and divide by
the number of choices of $i$, comparable to $N$ for $N\ge 24K$.
Retention multiplies the bound by at most the reciprocal
retained mass.
\item Before $B,D_i$ are given, the conditional symbol kernel
at the shifted origin is the original one by the stopping
observation of \cref{subsec:account} and {\hyperref[lem:kernel]{Lemma~\ref*{lem:kernel}}}.
Both $B$ and $D_i$ have boundedly many possibilities after the
new past and directions are known. The point is specified
within $O(2^{-a+K})$, and $x$ is a linear function of the
point of uniformly bounded norm, with $i=a-N$. The two
auxiliary labels then use only $C$. Thus by
\cref{subsec:account} the word divergence in \eqref{eq:KL}
is $O(1)$ on average before retention and remains bounded
for any retained fraction.
\end{enumerate}
As a result \eqref{eq:keptmass} and \eqref{eq:othermass}
apply with $\delta_+$ along every sequence $K\to\infty$,
$N\ge24K$. Along sequences with $N$ sufficiently large at each
$K$ that \eqref{eq:allt} and \eqref{eq:latent-motion} satisfy
the bounds of {\hyperref[lem:motion]{Lemma~\ref*{lem:motion}}}, it follows that for every
$c>0$
\begin{equation}\label{eq:small}
       \lim_{K\to\infty}\limsup_{N\to\infty}
          \PP\{2^i|x_1-x_2|\ge c\}=0.
\end{equation}
Here and below $N$ ranges over the proposed sequence. If the
iterated assertion failed, take a subsequence of $K$ and for
each of its terms take $N$ arbitrarily large with probability
bounded below, making the $o_N(1)$ failure terms smaller than
$2^{-K}$. The translation test would give a contradiction.

\subsection{Summing the information in the difference}

Fix an integer $b_0\ge1$. For $l>b_0$ large, use $x_2$ to
predict the level-$(i+b_0)$ cell associated to the first
sample. By \eqref{eq:small} with $c=2^{-b_0}$, adjoining a
bounded number of neighbors suffices with probability tending
to one in the iterated limit. The error $O(2^{-i-l})$ between
a representative and the location of a possible point of the
sampled cell is harmless even if that cell meets a grid
boundary. The prediction is conditionally independent given
$C$. Without the prediction there are at most $2^{d b_0}$
subcells. By first coding the failure indicator we obtain
\[
    \limsup_{K\to\infty}\limsup_{N\to\infty}
              H(D_{i+b_0}\mid P,i,D_i,B)\le C_d ,
\]
with $C_d$ independent of $b_0$. Give the exact $z$ instead of
$B$ to decrease this entropy. Summing over $i$ now telescopes:
each one-level increment in $H(D_j\mid P,z)$ away from the ends
is counted $b_0$ times. The missing end increments cost
$O_d(K+b_0+1)$ in the total entropy, since $D_0$ has bounded
support. Thus $\limsup_N H(D_L\mid P,z)/L\le C_d/b_0$.
Let $b_0\to\infty$ to contradict {\hyperref[lem:far]{Lemma~\ref*{lem:far}}}. This proves
the separation statement.

\subsection{Counting the lifts}

For a fixed rank, disintegrate each lift over the full base and
write $\lambda_\omega$ for the conditional direction law.
Take the relatively independent product of a strict ergodic
lift with itself over the base. If the conditional support is
infinite with positive probability, then for every $\epsilon>0$
there is positive probability that the two directions are
distinct and have distance less than $\epsilon$. Indeed in an
infinite compact support there are two distinct sufficiently
near support points with disjoint neighborhoods of positive mass.
The largest principal angle is invariant along the trajectory.
Restrict to a positive-mass dyadic band as in (ii) arbitrarily
near zero. The conditional joint law is stationary with both
marginals unchanged by ergodicity. This contradicts separation.
Thus the support is finite almost surely. The mass of the
sampled atom is invariant under the lifted shift and hence
constant, giving uniform weights and constant cardinality.
The conditional law is a function of the past by {\hyperref[lem:kernel]{Lemma~\ref*{lem:kernel}}}.

Finally use the distance on lifts given by the mean distance of
their conditional kernels in a bounded metric inducing weak
convergence on probability measures on the Grassmannian. Add
the absolute difference of the rates to this distance. This is
a separable metric space, by approximation of the measurable
kernels by simple functions using a countable generating algebra
of the base and a countable dense set of values, and by
separability of $\R$. If there were uncountably many strict
ergodic lifts of this rank, there would be one such lift
approximated in this metric by distinct such lifts. In their
relatively independent joinings with the fixed lift the pair
marginals on the two directions tend weakly to those in the
relative self-product. This follows by testing continuous
functions of a pair, or taking almost surely convergent
subsequences of the kernels. In the limit a pair is equal with
positive probability. Hence the approximating pairs have positive
probability in arbitrarily small angle neighborhoods of the
diagonal. Exact equality has probability zero for distinct
ergodic marginals, by invariance. Select a positive-mass
dyadic band in each sufficiently small neighborhood. Again
restriction leaves the marginals unchanged. This violates
separation since the rates converge. There are finitely many
ranks, proving countability.

\section{From moving kernels to smooth images}\label{sec:smooth}

In the setting with states put $\mu_\omega=\Law(Y\mid\cP)(\omega)$.
We prove \eqref{eq:smooth} and the $C^1$ lower bound with
$\mu_\omega$ in place of $\mu$. The right side uses the finite
families over the marked base. Until we remove the history, $F$ may even be
chosen measurably from $\cP$, with the evaluation of the map
and derivatives jointly measurable. We then pass to the unconditional
law for fixed $F$ and state-independent translations when $h$
is the entropy rate of the letters. In particular this proves
\cref{th:smooth}.

In dimension calculations one can use $m$-cells instead of balls
at the sampled point, even for a conditional distribution. The
cell is in a ball of comparable radius. A ball of radius $2^{-m}$
lies in a bounded list of neighbors. The ratio of the sum of the
neighbor masses to the sampled cell mass has bounded expectation
by summation, so its log contributes $o(m)$ almost surely by
Borel--Cantelli. Constant shifts in $m$ do not affect the limits.

\subsection{A pathwise lower bound}

Let $F$ be $C^1$ near the compact set of possible coded points. Fix an almost sure trajectory
for the estimates below, and set
\[
     S=\ker DF(Y),\qquad S_i^*=O_{A_i}^{-1}S,\qquad
                       Z_m=[F(Y)]_m .
\]
The star distinguishes this subspace from the state variable.
Take any weak limit $\xi$ of the empirical measures of
$(\sigma^i\omega,S_i^*)$ for $0\le i<\floor{m/\chi}$.
It is an invariant lift of the original base, by continuity of
the skew product and the ergodic theorem. We claim that along
the corresponding subsequence,
\begin{equation}\label{eq:path}
            \liminf_m \Info(Z_m\mid\cP)/m\ge s_S(\xi).
\end{equation}

Let $r=\rank DF(Y)$. For the proof use a finite list of alternative
codes, one per possible $r$. Consider $r>0$, the other case
being immediate. Given the prefix $A_i$, put $b_i=f_{A_i}(0)$.
For all sufficiently large $i$ along this trajectory $b_i$ is in
the domain of $F$. Use the top $r$ singular directions of
$DF(b_i)$ with a measurable tie convention and the corresponding
truncated pseudoinverse $L_i$. The $r$th singular value is eventually
bounded away from zero while all later ones tend to zero.
Thus $\norm{L_i}$ is eventually bounded and $L_i DF(b_i)$
converges to $\pi_S$, by continuity of the spectral projection
across the gap. With $c_m$ the center of $Z_m$,
\[
 O_{A_i}^{-1}L_i\big(2^{T_i}(c_m-F(b_i))\big)
                =\pi_{S_i^*}Y_i+o_i(1)+O_\omega(2^{T_i-m}).
\]
Indeed $Y=b_i+2^{-T_i}O_{A_i}Y_i$ and the first-order remainder
is uniform near $Y$. The conjugated kernel of the truncated
matrix likewise approximates $S_i^*$. One can use default
predictors if any of the prescribed operations are undefined.

For each of the countably many continuous predictors from
\cref{sec:base}, use these inputs together with the history
obtained from $\cP,A_i$. This is a valid conditional code for
$A_l$ given $\cP,Z_m$, with $l=\floor{m/\chi}$. For $i$ in the
first $(1-\eta)$ fraction, $2^{T_i-m}$ is exponentially small
eventually, and the Ces\`aro cost of the $o_i(1)$ errors vanishes.
The last fraction contributes at most a bounded constant times
$\eta$ for this predictor. Passing to the weak limit gives,
by \eqref{eq:coding} and Borel--Cantelli,
\[
    \limsup_m l^{-1}\Info(A_l\mid\cP,Z_m)
                 \le H_\xi(W_0\mid\cP,S,\pi_SY).
\]
Take $\eta$ to zero, then the countable infimum. No choice of
subsequence was needed for the almost sure code inequality.
Since $\Info(A_l\mid\cP)/l\to h$ by \eqref{eq:state} and
ergodicity, the chain rule proves \eqref{eq:path}.

\subsection{Keeping the initial ranks}

For each of the countably many strict lifts $\lambda$, the
finite family $\cD_\lambda(\omega)$ can be modeled as an unordered
tuple in a compact symmetric power of its Grassmannian. Its size
is constant almost surely, and
$\cD_\lambda(\sigma^i\omega)=O_{A_i}^{-1}\cD_\lambda(\omega)$
on a common full set. The empirical distribution of the base
and this tuple tends to the corresponding graph law by the
ergodic theorem, for all these tuples simultaneously. This uses
only measurability of the graphs. We can take all tuples together
in a countable product.

Extend the chosen empirical limit $\xi$ by adjoining these
coordinates and passing to a further subsequence. At every time
$i$ and for every $\lambda$, the multiset of singular value
lists of $\pi_{S_i^*}|_L$ for $L$ in the transported tuple
is precisely the multiset at time zero. The singular values,
with zeros included, are continuous in the pair of subspaces,
as is the resulting unordered multiset. This equality therefore
holds in the limit and in almost all its ergodic components,
simultaneously for the countable list. We use the singular
values here because rank alone is not continuous. The tuple
marginals with the base are the prescribed graph laws, also
in almost every ergodic component since each graph law is
ergodic.

In any such ergodic component apply {\hyperref[prop:strict]{Proposition~\ref*{prop:strict}}} to its
$S$ marginal. The witnessing strict lift $J$ has some law
$\lambda$ from the list. It is supported over the base on
$\cD_\lambda$, regardless of how it is joined to $S$. Hence
the rank in \eqref{eq:witness} occurs in the \emph{initial}
tuple for that $\lambda$. Every component rate therefore equals
one of the values
\begin{equation}\label{eq:values}
          s_\lambda+\rank(DF(Y)|_L),\qquad
              \lambda\in\cJ,\quad L\in\cD_\lambda(\omega)
\end{equation}
at the chosen trajectory. We used that the ranks for $DF(Y)$
and $\pi_S$ coincide on every subspace. By affinity and
\eqref{eq:path}, the lower local dimension is at least the
infimum in \eqref{eq:values}.

\paragraph{Attainment and the value in each component.} At a typical trajectory
with its limiting extended lift, fix one of the components
described above. For \emph{any} strict $\lambda$ join its finite
tuple to that component and choose one entry realizing the
least rank with the current $S$. In case of ties give all
minimizers equal probability. This is a stationary joint law
by rotation equivariance. Its $J$ marginal has law $\lambda$:
it is dominated by the fixed tuple size times $\lambda$, and
$\lambda$ is ergodic. Its rank is the least rank in the initial
tuple by singular-value preservation. Thus \eqref{eq:rank-upper}
bounds the component rate above by \emph{each} term of
\eqref{eq:values}, whereas \eqref{eq:witness} realizes the
component rate as one such term. This argument is pathwise and
avoids taking an intersection of full sets over arbitrary
linear maps.

\subsection{A smooth upper bound, including critical points}

We give a deterministic fact for any compactly supported
probability $\rho$ on $\R^d$, any fixed subspace $L$, and
any $C^\infty$ map $F$ near its support. For $\rho$-almost every $y$,
\begin{equation}\label{eq:critical}
 \overline d_{\loc}(F_*\rho,F(y))\le
 \overline d_{\loc}((\pi_L)_*\rho,\pi_L y)+\rank(DF(y)|_L).
\end{equation}
We prove the needed local covers rather than assuming a regular
value condition.

Work on the stratum of rank $r$ along $L$. Choose $r$ output
coordinates $F_1,\ldots,F_r$ with independent differentials
along $L$. Complete $u=(\pi_L y,F_1(y),\ldots,F_r(y))$ to local
smooth coordinates $(u,v)$, using orthonormal coordinates for
the initial projection. Write the remaining output as $G(u,v)$.
On the stratum $D_vG=0$, since the chosen differentials account
for the full rank along $L$. This includes $r=0$.

We cover the stratum by countably many local pieces keeping $u$
unchanged, until all positive-order pure derivatives in the
remaining $v$ variables vanish on a piece, or there are no such
variables. Indeed at a point where the first nonzero pure
derivative has order $b\ge2$, choose a derivative of order $b-1$
in that component with a nonzero derivative in some $v$ coordinate.
On the subset with this first order $b$ it vanishes. By the
implicit function theorem solve its zero equation for that
coordinate, preserving $u$. The restricted $G$ still has zero
first $v$ derivatives at the retained points by the chain rule.
Use a countable chart cover for every choice and repeat, strictly
reducing the number of free $v$ coordinates. All subsets can be
taken Borel. Work in relatively compact smaller boxes to bound
the derivatives used at any fixed order.

For every integer $b_0\ge1$, Taylor's formula on a final piece
gives, for two of its points,
\[
            |F(y)-F(y')|\le C_{b_0}
                 (|u-u'|+|v-v'|^{b_0}).
\]
First vary $v$ at the initial $u$ and then vary $u$. Over one
$m$-cell of $\pi_L y$, mesh $2^{-m}$ on the $r$ selected outputs
and $2^{-m/b_0}$ on the remaining $v$ coordinates gives at most
$C'_{b_0}2^{(r+d/b_0)m}$ possible $m$-cells of $F(y)$ on the
piece. Given the initial cell, the probability of sampling a
point in the piece whose output cell has conditional probability
below $2^{-(r+d/b_0+\epsilon)m}$ is at most
$C'_{b_0}2^{-\epsilon m}$. Sum over $m$ and apply Borel--Cantelli.
The unconditional output cell mass is at least the joint
cell mass. Send $b_0$ to infinity and $\epsilon$ to zero, and
use the countable cover to obtain \eqref{eq:critical}.

For a strict $\lambda$, disintegrate over $\cP,J$. The conditional
point distribution is $\mu_\omega$ by {\hyperref[lem:kernel]{Lemma~\ref*{lem:kernel}}}. By
{\hyperref[lem:rate]{Lemma~\ref*{lem:rate}}} the upper local dimension in the first projection
on the right of \eqref{eq:critical} is almost surely $s_\lambda$.
Apply \eqref{eq:critical} separately under each conditional law.
The final inequalities are measurable by the cell formulas,
so no common choice of charts for uncountably many subspaces
is necessary. Since the conditional direction law over the
full base gives positive weight to every entry of its finite
tuple, we obtain the upper bound for all entries simultaneously,
and then for every $\lambda$ by countability. This proves
the conditional version of the formula.

\subsection{Removing the initial history}

Suppose $h$ equals the entropy rate of the letter process,
the translations are state-independent and $F$ is fixed. For
$Z_m=[F(Y)]_m$ we have
\begin{equation}\label{eq:remove}
                 \Info(Z_m\mid\cP)-\Info(Z_m)=o(m)
                        \quad\text{almost surely}.
\end{equation}
Here are details to allow singular conditional laws. Take
$l=\ceil{C m}$ with $C$ fixed so large that the image of a
length-$l$ cylinder has diameter $O(2^{-m})$. Choose a
representative output cell for each prefix meeting the support.
The prefix likelihood ratio of conditional to marginal law has
logarithm $o(m)$ almost surely, by the conditional chain rule
and ergodic theorem on one side and the Shannon--McMillan--Breiman
theorem on the other. This property passes to the representative
cell. Indeed given the past, the probability that the prefix
ratio is at most $2^{\epsilon m}$ while the corresponding cell
ratio exceeds $2^{2\epsilon m}$ is at most $2^{-\epsilon m}$,
by summing the marginal weights in those classes. The probability
of a sampled cell ratio below $2^{-\epsilon m}$ is at most
$2^{-\epsilon m}$ as well. Apply Borel--Cantelli. Finally the
representative and true output cells determine each other to
bounded lists under both laws. The two realized informations
differ by $o(m)$ almost surely under each law by the chain rule
and \eqref{eq:coding} on those lists. This proves \eqref{eq:remove}.
A constant state always satisfies the entropy equality, proving
\cref{th:smooth}.

\section{Affine spans and nonlinear readings}\label{sec:fibres}

\subsection{A property of the conditional measures}

Here and below $\dir L$ is the linear subspace parallel to an
affine space $L$.

\begin{lemma}[Conditional nonconcentration]\label{lem:fibre}
For an ergodic lift $J$ let $\rho$ be the conditional law of $Y$
given either row of \cref{sec:adaptive}. Put
$L=\aff\supp\rho$. Its dimension is almost surely constant, and
$f_{W_i}L_{i+1}=L_i$ along almost every trajectory.
For almost every conditioning, $\rho$ gives zero mass to
\emph{every} $C^1$ submanifold of positive relative codimension
in $L$.

For the ordinary row denote the affine space by $L(\omega)$ and
its direction by $U(\omega)$. The lift $U$ is strict with rate
zero. In each strict lift $J$, almost surely
\begin{equation}\label{eq:aff}
 J\subseteq U,\qquad
 \aff\supp\Law(Y\mid\cP,J,\pi_JY)=\pi_JY+J .
\end{equation}
\end{lemma}
\begin{proof}
The direction of the affine span is the image of the covariance
matrix and the mean is a point in the span, giving measurability.
In either row, giving one letter refines the conditioning exactly
to that at the next step. Thus $f_{W_i}L_{i+1}\subseteq L_i$
almost surely. Stationarity gives equal dimensions, hence equality,
and ergodicity gives a constant dimension $a$.

Assume $a>0$. With positive probability the smallest of the $a$
positive eigenvalues of the covariance is at least some fixed
$\kappa>0$. At every such time, the mass in the $\delta$-neighborhood
of any relative affine hyperplane in the current span is at most
$1-\delta$, for some fixed $\delta>0$. Indeed, for a unit normal
in the span the variance is at least $\kappa$. If an interval of
length $2\delta$ carries mass greater than $1-\delta$ the
variance is at most $\delta^2+C\delta$ by boundedness. Almost
every path visits these times infinitely often.

Now fix an initial conditioning for which almost every future has
this recurrence, and for which the conditional laws after each
finite prefix agree with the corresponding updated laws. This
is a full-measure requirement involving only countably many
prefixes. Under this \emph{fixed} law suppose a $C^1$ submanifold
in $L$ of smaller dimension has positive mass. Use a single
embedded chart of positive mass. On almost every path landing
there, the conditional probability of landing there given the
first $n$ letters tends to one by martingale convergence.
Within the prefix image, of diameter $O(2^{-T_n})$ about that
point, the chart lies within $o(2^{-T_n})$ of a relative tangent
hyperplane. Pull back by the prefix similarity. This contradicts
the returning nonconcentration times. The chart can be chosen
after the initial law has been fixed.

In the ordinary row the law given $\cP,J$ is the one given
$\cP$. In particular $U$ is an ergodic graph lift and $\pi_UY$
is determined by the past. Conversely, if a lift $H$ has rate
zero then \eqref{eq:exact} shows that $\pi_HY$ is independent
of all future letters given $\cP,H$. These data and the letters
determine the point, so the projection is determined by
$\cP,H$ and $U\subseteq H$. This proves strictness of $U$.
For a strict $J$, intersection with $U$ preserves its rate:
on the known affine span, projection off $J\cap U$ and projection
off $J$ have the same fibres. Use {\hyperref[lem:kernel]{Lemma~\ref*{lem:kernel}}}. Strictness
now gives $J\subseteq U$.

In the relative row let $H$ be the direction of the conditional
span. It is a stationary subspace of $J$ by the first part of the
proof. It is known given $\cP,J,\pi_JY$. In fact it is known given
$\cP,J$, since it is a function of the full marked path and $J$,
and {\hyperref[lem:kernel]{Lemma~\ref*{lem:kernel}}} applies to the tuple. Given also $\pi_JY$,
the observation $\pi_HY$ is determined by the conditional span.
This gives $s_H=s_J$, so strictness gives $H=J$ and proves
\eqref{eq:aff}.
\end{proof}

For a real analytic map $F$ defined on $\R^d$ we may therefore
replace $\rank(DF(Y)|_J)$ in the formula by
\begin{equation}\label{eq:generic}
                \max_{x\in L(\omega)}\rank(DF(x)|_J).
\end{equation}
Indeed a nonzero maximal minor is analytic on the affine space.
Its zeros are covered by countably many smooth hypersurface
patches, by using a derivative of order one less than the first
nonzero derivative at each zero and the implicit function theorem.
One may instead use a connected relatively open domain in the
affine span containing the conditional support. Apply the lemma
under the fixed history for each entry of the countable list.

\subsection{Polynomial tests after discarding a small set}\label{subsec:tests}

We give a quantitative consequence in the form needed for tests
chosen with partial information. It uses no mixing rate.
Under either conditioning $\cB_0$ of \cref{sec:adaptive},
work in orthonormal coordinates $x$ on $L$ centered at the
conditional mean. Use a measurable basis, for instance by
projecting coordinate vectors and applying Gram--Schmidt in
the first possible order. Let $\|Q\|$ denote the Euclidean
coefficient norm in these coordinates.

\begin{proposition}\label{prop:tests}
Fix a degree bound $D\ge1$ and $\gamma>0$. There are constants
$c>0$, $m_0$ and increasing events $G_m$ with
$\PP(\bigcup_m G_m)=1$ such that, for almost every conditioning,
for all $m\ge m_0$ and \emph{all} polynomials $Q$ of degree at
most $D$ and norm one,
\begin{equation}\label{eq:uniform-polynomial}
 \PP\big(G_m,\ |Q(x)|\le 2^{-\gamma m}\,\big|\,\cB_0\big)
                         \le 2^{-cm}.
\end{equation}
Here $x$ represents the sampled point. No rate is asserted for
the discarded mass.
\end{proposition}

\begin{proof}
If the affine dimension is zero the claim is immediate. At
positive dimension the conditional expectation of $Q(x)^2$
is positive for every unit polynomial by {\hyperref[lem:fibre]{Lemma~\ref*{lem:fibre}}}
and the zero set argument above. Its minimum is positive
by compactness and measurable by taking a countable dense set.
Consequently for some $\eta>0$ there is a set of histories
of positive probability on which every such polynomial has
conditional probability at least $\eta$ of absolute value
greater than $2\eta$. Indeed restrict the minimum to be
bounded below and use the uniform bound for unit polynomials
on the bounded coordinate ball. Call these histories good.

Given a prefix through time $i-1$, transport the initial
polynomial to current coordinates. By affine span covariance
this is substitution by an invertible similarity between the
coordinate spaces, with bounded translation and ratio
$2^{-T_i}$. The transported polynomial has norm at least
$C^{-1}2^{-D T_i}$, by expanding the inverse substitution.
Choose $\beta>0$ with $D\beta\max_a\tau_a<\gamma$.
At any good time $i<\beta m$, for all sufficiently large $m$,
the event in \eqref{eq:uniform-polynomial} requires the
transported polynomial, normalized again, to have absolute
value at most $\eta$. There is a fixed length $l$ such that
the conditional probability of the next $l$-blocks which can
satisfy this requirement is at most $1-\eta$. In fact, in each
positive-mass block the point has diameter $O(2^{-l\min_a\tau_a})$
and the normalized polynomials have uniformly bounded first
derivatives on the coordinate ball. Take the oscillation less
than $\eta$. A block containing a point of absolute value
greater than $2\eta$ in its conditional support is excluded.

By ergodicity almost every trajectory has at least $\theta m$
good times below $\beta m$ eventually, for some $\theta>0$.
Let $G_m$ require this count for every integer from $m$ onwards.
Test the first good time and recursively the first one at least
$l$ steps after each test, up to $\beta m$. On $G_m$ there are
at least $\floor{\theta m/l}$ tests. Each test time is known
before its block is read, using the initial conditioning and
the prefix. At each such node continue only through blocks that
can pass. The surviving mass through $j$ tests is at most
$(1-\eta)^j$ by conditioning successively on the disjoint
prefixes at the next test, dropping paths that fail to reach it.
This proves \eqref{eq:uniform-polynomial}, with $c$ decreased
if necessary. All conditional assertions at nodes may be fixed
on one full set since there are countably many prefixes and
the good-history bound is uniform in the polynomial. The
possibly nonpredictable event $G_m$ was used only for the count,
never as a new conditioning for the block estimate.
\end{proof}

For example, let a discrete label $C_m$ have
$H(C_m\mid\cB_0)=o(m)$ and choose a unit polynomial from the
history and that label. The probability of absolute value
at most $2^{-\gamma m}$ tends to zero. The sampled label has
conditional probability below $2^{-cm/2}$ with probability
$o(1)$ by Markov's inequality. For the other labels take a
union over at most $2^{cm/2}$ tests on the same $G_m$.
The argument works also under a fixed typical coarser
history, provided the conditional entropy hypothesis holds
there. An additional independent parameter can be supplied
before selecting the label and charged conditionally.

\subsection{Adding one coordinate}

In the next formulas $s=s_{\{0\}}$ is the point dimension, and
$d(B)$ at a sample is the local dimension of its linear reading
$BY$ under the conditional law given $\cP$. We also write $d(F)$
for smooth readings. Under the hypotheses for removing the
history these are the corresponding dimensions under $\mu$ for
fixed maps. In particular $d(I)=s$, and the expressions for
all readings are at most $s$, either by the Lipschitz bound or
by using a minimizer for the identity.

Let $\phi$ be a real analytic scalar function on $\R^d$ whose
directional derivative in each nonzero direction in $U$ is not
identically zero on $L(\omega)$, almost surely. For every linear
map $B$,
\begin{equation}\label{eq:one}
                        d(B,\phi)=\min(s,1+d(B)).
\end{equation}
In fact for an entry $J$ on which $B$ is injective the contribution
to the minimum for the pair is $s_J+\dim J\ge s$. Otherwise
a nonzero vector in $J\cap\ker B$ supplies one more rank by
\eqref{eq:generic}. This proves the lower bound. Use the
minimizers for the identity and for $B$ to obtain the upper bound.

The squared distance from any fixed point satisfies the hypothesis.
This gives the same formula with a distance in place of its square:
away from zero taking the square root is locally bi-Lipschitz
with locally bi-Lipschitz inverse. If the sampled distance is
zero with positive probability, then $s=0$ by exact dimensionality
in the ordinary setting, or one may work under the fixed
conditional law. A vector of distances to $y_0,\ldots,y_b$ is
handled by squaring and subtracting the first squared distance
from all the others. The linear reading consists of the inner
products against $y_i-y_0$. If $s>0$ the finite list of centers
has mass zero, and if $s=0$ all these Lipschitz images have
dimension zero.

There is also a reduction for an arbitrary scalar analytic $\phi$.
Let $V\subseteq U$ consist of its directions of identically
vanishing derivative on $L(\omega)$. Then
\begin{equation}\label{eq:inactive}
                            d(\phi)=\min(1,d(\pi_V)).
\end{equation}
The entries $J\subseteq V$ have the same contribution to the
two minima. Every other entry contributes at least one to
each. Use $d(\phi)\le1$. If $V$ depends on the history,
$d(\pi_V)$ refers to the conditional reading with that history
fixed. The proof of \cref{sec:smooth} allows this choice.

There is a first-derivative variant for one scalar reading.
Suppose a $C^1$ scalar function $\psi$ on $\R^d$ has the
property that, on each affine space of positive dimension,
its restriction has at most countably many critical points.
Then $d(\psi)=\min(s,1)$. Indeed, for each strict $J\ne0$,
give $\cP,J,\pi_JY$. By \eqref{eq:aff} and {\hyperref[lem:fibre]{Lemma~\ref*{lem:fibre}}}
the resulting law on $\pi_JY+J$ has no atoms, so it misses
those critical points. Apply the $C^1$ lower bound and use the
dimension of the line and the local Lipschitz bound for the
upper estimate. This includes every $C^1$ strictly convex
function, since its restriction has at most one critical point.
In particular one may use distance for a strictly convex norm
smooth of class $C^1$ off the origin, by squaring the norm first.

\subsection{Radial projections}

For $s>0$ fix $y\in\R^d$ and let $R_y(x)=(x-y)/|x-y|$ for
$x\ne y$. Almost surely
\begin{equation}\label{eq:radial}
 d(R_y)=
 \begin{cases}
 s& y\notin L(\omega),\\
 \min(s,\dim U-1)& y\in L(\omega).
 \end{cases}
\end{equation}
To use the smooth formula, cover the punctured space by a
countable family of annuli on each of which $R_y$ agrees with
a globally smooth map. For points in an annulus of positive
measure the reading of the restricted measure and the two
unrestricted readings have the same local dimensions there.
Indeed the ratio of the restricted cell mass to either full
cell mass tends to a positive value at restricted-almost every
output, by conditional expectation on the increasing cell fields.
Work under the fixed conditional law, or use the same argument
for the unconditional version.

The kernel of the differential is the line through $Y-y$.
For $J$ of positive rate, $\pi_JY$ has no atoms under the
conditional law by {\hyperref[lem:rate]{Lemma~\ref*{lem:rate}}}. Thus $Y-y\notin J$ almost
surely, and the contribution is $s_J+\dim J\ge s$. The only
strict lift of rate zero is $U$ by {\hyperref[lem:fibre]{Lemma~\ref*{lem:fibre}}}, and it
loses one rank precisely for $y\in L(\omega)$. Using $d(R_y)\le s$
proves \eqref{eq:radial}.

\section{Products with unrelated contraction ratios}\label{sec:products}

Let $X=(X_1,\ldots,X_b)$ have independent coordinates in
$\R^{d_1},\ldots,\R^{d_b}$, each with a stationary ergodic
coding as in \cref{subsec:main-smooth}, using separate systems
and laws. Write $\mu^{\times}$ for its law, $s_i$ for the
dimension of the $i$th law, and $s=\sum s_i$. The product is
exact dimensional of dimension $s$ by the product ball bounds.
In this section $d(F)$ denotes the local dimension of the
unconditional image of the product at $F(X)$. We show that it
exists almost surely for each smooth $F$. Equations
\eqref{eq:one}--\eqref{eq:radial} hold for the product, taking
the product of the conditional affine spans in the original
coordinates. As before the comparison map in \eqref{eq:inactive}
must be read conditionally when $V$ depends on the histories.

\subsection{A common time step}

For one factor, suppress the index and use the suspension with
coordinates $(w,u)$ and probability
\[
                dp_0(w)\,du/\chi,\qquad 0\le u<\tau_{W_{-1}} .
\]
We use remaining time as the second coordinate. Advance by one
unit, reading the block $A_l$ with
\[
       l=\min\{j\ge0:u+T_j\ge1\},\qquad
       (w',u')=(\sigma^l w,u+T_l-1).
\]
Boundary times have zero measure throughout. The map preserves
the indicated probability. For example, a step shorter than
$\min_a\tau_a$ translates the interval downward, filling its
missing upper end from the preceding interval by the shift,
which preserves the base probability. Compose such steps.
This also gives a two-sided process. The set of possible blocks
is finite, including an empty block when needed. The rescaled
point $\widetilde X=2^{-u}X$ obeys
\[
       \widetilde X
       =2^{-u} f_{A_l}(0)+2^{-1}O_{A_l}\widetilde X',
       \qquad \widetilde X'=2^{-u'}X(w').
\]

Use the product of these probability spaces with simultaneous
unit steps. Take the letter to be the tuple of read blocks
and the state to be the vector of remaining times, in the
compact product of closed time intervals. These define a
stationary system of the kind in \cref{sec:base}: the linear
part is one half times a block orthogonal matrix determined
by the letter, the translation is continuous in the state,
and the state update is determined by the state and the letter.
The marked history gives exactly the original pasts and current
remaining times modulo null sets. Concatenate all previous
blocks to recover the pasts. Conversely the pasts and present
times determine the preceding blocks by moving backwards,
as all traversed letter lengths are then known.
Consequently, given the marked history, the original future
sequences have their original independent conditional laws.
The length bias depends only on the past.

\subsection{Conditioning and undoing the change of coordinates}

The joint time-one system need not be ergodic. In its ergodic
decomposition the conditional future kernel given the history
is unchanged. Indeed invariant events are measurable in the
completed past by approximating them with finite windows and
translating these windows into the past. Disintegrate the
cylinder identities over that invariant field using countable
generators. Thus almost every component has conditional point
dimension $s$, by {\hyperref[lem:rate]{Lemma~\ref*{lem:rate}}} in the original factors and
the product ball bounds. Its conditional affine span is the
rescaled product of the original ones.

Write $D_u$ for the diagonal linear map multiplying block $i$
by $2^{-u_i}$. Apply the conditional formulas in
\cref{sec:smooth,sec:fibres} in each such component, using
$F\circ D_u^{-1}$ as the map, which is allowed since $u$ is
known from the history. In particular the subspaces in ranks
are transformed by $D_u^{-1}$. For radial projection the lost
rank corresponds to $X-y$ lying in the transformed subspace,
so \eqref{eq:radial} holds in the original coordinates as well.
For \eqref{eq:inactive} one can use the map
$\pi_V D_u^{-1}$ in the rescaled coordinates. Its kernel is
$D_u V$ and ranks in the proof depend only on kernels.
The resulting conditional dimension conclusions are measurable
in the original data, as can be seen from cell probabilities,
the means and covariance matrices, and for the space of inactive
directions by testing derivatives on a countable dense set of
the affine span. Thus they hold in the stationary product.
No choice of a countable family common to all ergodic components
is needed.

For each fixed smooth map in the original coordinates, remove
the pasts by the proof of \eqref{eq:remove}. Use the tuple of
original prefixes of length $\ceil{Cm}$ with $C$ large for
all the factors. The prefix likelihood ratio is the product
of the original ratios and has logarithm $o(m)$ almost surely.
This argument is under the original product law. Adding the
suspension times does not affect the conditional future and
the marginal law of the full original paths in the suspension
is equivalent to the original product, with bounded positive
density and reciprocal. The conditional conclusions in original
coordinates therefore hold also for the original histories.
This proves the assertions, including the annular argument
for radial projections. The $C^1$ scalar conclusion of
\cref{sec:fibres} applies as well, since the condition on
critical points is unchanged under invertible linear
transformations.

\begin{corollary}\label{cor:scalar-product}
Let all $d_i=1$ and all $s_i>0$. If a real analytic scalar
function $\phi$ on $\R^b$ has no nonzero direction of identically
vanishing derivative, then $\phi_*\mu^{\times}$ is exact
dimensional of dimension $\min(1,s)$. This applies in particular
to $X_1\cdots X_b$. For general analytic $\phi$ the dimension
at the sampled point is the local dimension of the projection
off its fixed space of inactive directions, capped at one.
\end{corollary}
\begin{proof}
The conditional affine span in each factor is the line by
positive conditional point dimension. Apply \eqref{eq:inactive}.
For the product function the $b$ partial derivatives are distinct
monomials and hence linearly independent.
\end{proof}

One further application works even with varying affine spans.
For two independent factors $X_1,X_2$ in the same Euclidean
space the local dimension of the law of $|X_1-X_2|$ at the
sampled value is the local dimension of the difference law
at $X_1-X_2$, capped at one. Indeed the derivative of
$|x_1-x_2|^2$ in any direction $(v_1,v_2)$ of the conditional
affine span with $v_1\ne v_2$ cannot vanish identically there,
as is seen along that direction itself. Thus an entry contributes
rank zero precisely when the difference map vanishes on it.
The argument of \eqref{eq:inactive} applies, and an atom at
zero gives zero local dimension on both sides.

\section{Exceptional sets for a stationary law}\label{sec:loci}

Return to the setting of \cref{th:smooth}, with one system.
For a compactly supported probability $\nu$ write
\[
 \dim_*\nu=\inf\{\dimH A:A\text{ Borel},\ \nu(A)>0\}.
\]
This equals the essential infimum of the lower local dimension.
Indeed an eventual bound $\nu(B(x,r))\le r^\alpha$ on a
positive-mass subset gives the usual mass bound on its Hausdorff
dimension. In the other direction, at each level $m$ the cells
of mass greater than $2^{-\alpha m}$ number at most $2^{\alpha m}$,
and their limsup has dimension at most $\alpha$. Use the
ball--cell comparison from \cref{sec:smooth}.

\begin{theorem}[Algebraic description]\label{th:algloci}
For fixed output dimension $k$ and $u\in\R$, the set of matrices
\[
       \{B\in\R^{k\times d}:\dim_* B_*\mu<u\}
\]
is a countable union of homogeneous real algebraic sets. Each
is cut out by finitely many rank conditions $\rank(B|_L)\le r$
on fixed subspaces $L$. The family of possible conditions can
be chosen countable independently of $u$. In particular for
$k=1$ the exceptional sets are countable unions of linear
subspaces.
\end{theorem}

\begin{proof}
By \cref{th:smooth} the strict inequality holds precisely if,
for some strict lift of law $\lambda$ and integer $r\ge0$ with
$s_\lambda+r<u$, the event $\rank(B|_J)\le r$ has positive
$\lambda$-probability. Here we use the positive conditional mass
of each entry in the finite family, countability, and the
strict threshold. This event is the simultaneous vanishing
of the minors of size $r+1$ of $BP_J$. Treat vacuous conditions
as the full space.

For this law and rank, map $J$ to the vector of all monomials
through degree $r+1$ in the entries of $P_J$, including the
constant. Each required minor is a linear functional of this
vector with coefficients depending on $B$. Decompose its
distribution into countably many nonzero pieces, each supported
on a linear space and giving zero mass to every proper linear
subspace there. To see this, work by increasing dimension.
At each dimension take all subspaces of positive remaining
mass. Their pairwise intersections have remaining mass zero,
so there are only countably many. Remove their union after
recording the restrictions, and continue to the ambient
dimension. On each piece, simultaneous vanishing on positive
mass is equivalent to identical vanishing on its linear span.
Test that span on a basis chosen from actual monomial vectors
in the piece. This gives finitely many restrictions on $B$
per piece and proves the claim.
\end{proof}

The proof gives the Schubert bounds of \cref{th:sharp} for
the strict inequality $\dim_* (P_V)_*\mu<u$, with
$s=\dim\mu$: from each relevant piece keep even a single
representative $L$ and use $s_\lambda\ge(s-\dim L)_+$.
The closed-threshold Assouad statement below uses attainment
for a deterministic list on a single component.

\begin{corollary}[Varying all translations]\label{cor:translations}
Fix the stationary ergodic letter law and the linear parts of the
similarities in \cref{subsec:main-smooth}, with arbitrary real
entries. As the translations vary, the set of values of the
dimension of the coded measure is at most countable. For every
$u$ the parameters giving dimension strictly below $u$ form a
countable union of homogeneous real algebraic sets. In dimension
one these are linear subspaces.
\end{corollary}
\begin{proof}
Use one copy of $\R^d$ for each scalar translation parameter,
indexed by $(a,l)$ with $a\in\cA$ and $1\le l\le d$. On each
copy the linear part for letter $c$ is the original one.
Its translation in copy $(a,l)$ is $\id_{\{a=c\}}e_l$.
The resulting system is again a similarity system. The coded
point for translations $b$ is the linear reading
$\sum_{a,l}b_{a,l}X_{a,l}$ of this single system. Every such
reading is exact dimensional by {\hyperref[lem:rate]{Lemma~\ref*{lem:rate}}} for the
original system with those translations, and removal of the
history. Now use \cref{th:smooth,th:algloci}.
\end{proof}

\section{A stationary tree for a bounded set}\label{sec:tree}

We use dyadic digits with no rotations. A state will be a
probability on one-sided infinite digit strings. It need not be
determined by past digits. We include the construction so that
all the projections in \cref{th:list} use the same list.

\subsection{The state distribution}

Normalize $E$ by a similarity consisting of a translation and
a positive scalar into $[0,1)^d$. Let $s=\dimA E$. We use the
definition by covering $E\cap B(x,R)$ by at most
$C_\alpha(R/r)^\alpha$ balls of radius $r$ for all $x\in E$
and $0<r<R$, with $s$ the infimum of such exponents.
Use the alphabet $\cA=\{0,1\}^d$ and maps $f_a(y)=(y+a)/2$.
Give each point of $E$ its usual half-open dyadic address.
Let $M_n$ be the largest number of distinct next $n$-digit
blocks among addresses of $E$ with a common finite prefix,
allowing an empty prefix. Then
\begin{equation}\label{eq:tree}
                         \lim_n n^{-1}\log M_n=s.
\end{equation}
Indeed $M_{n+m}\le M_n M_m$. A cube of side $R$ meeting $E$ lies
in a ball about a point of $E$ of radius $O_d(R)$, and a ball of
radius $2^{-n}R$ meets boundedly many descendants of that
mesh. This gives the upper bound from any $\alpha>s$.
Conversely a ball at a fixed scale meets boundedly many comparable
dyadic cubes, and covering their descendants at a level selected
within a fixed number of steps of $\log(R/r)$ suffices. Thus
any uniform exponential upper bound on $M_n$ supplies the
corresponding Assouad upper bound.

For each $n$ use a realizing prefix and one point from each
of its $M_n$ descendants. Give their infinite strings after the
common prefix equal weights. Call this probability $\rho_0$,
suppressing its dependence on $n$. Draw the string from it, and
let $\rho_i$ be the conditional probability of the remaining
string after its first $i$ letters have been read. The state
space of probabilities on the one-sided full shift is compact
metrizable. Average the laws of the two-sided marked trajectory
$(W_i,\rho_i)$ shifted by $0,\ldots,n-1$, padding negative
positions by a fixed symbol and state. Take a weak limit. It is
stationary and has the following two properties:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Given the full marked past $\cP_0$, including $\rho_0$,
the future letters have law $\rho_0$. The state update is by
restriction to the current letter and shifting.
\item The mean entropy of the first digit in $\rho_0$ is $s$.
\end{enumerate}
For (i) test any future cylinder against continuous functions of
finite marked past windows. Its conditional probability in the
approximating construction is the evaluation of the current
state on that cylinder, a continuous function of the state.
The update identities on cylinder sets $[w]$ are
\[
       \rho_i([W_i w])=\rho_i([W_i])\rho_{i+1}([w]).
\]
They are closed conditions, and the sampled letter has positive
probability almost surely by the first assertion. For (ii)
use continuity of the one-step entropy and the chain rule for
the $n$ letters of entropy $\log M_n$.

The same conditional-law and update properties hold in almost
every ergodic component. Indeed invariant events are measurable
in the completed past: approximate them in measure by finite
windows and translate those windows into the past, using
invariance. Disintegrate the countable cylinder test identities
over the invariant field. Thus \eqref{eq:state} holds in the
components.

We can keep two additional marks in the limiting argument.
At a node whose original cube is $x+[0,r)^d$, mark its lower
corner $x$ and its side $r$. A child changes $x$ by $O_d(r)$,
and at the $i$th step $r\le2^{-i}$. In the average limit the
side is zero and the location is a constant along each trajectory
in $\overline E$. The extra marks before passage to the limit
are known at the node and do not affect the conditional identities.
In each ergodic component the location equals a fixed $x_*$.
One may include the two marks in the compact state.

\subsection{All linear images at once}

At each finite stage the support of the coded state measure lies
in a translate of a scalar enlargement of a subset of $E$, inside
the unit cube. Here coding a state means taking its image by
the continuous map from infinite strings to $[0,1]^d$. Let
$\mathscr K$ be the closure of the set of states arising from
these enlargements, excluding the padding. The limiting state
is in $\mathscr K$ almost surely, also in almost every component.
For \emph{each} $\rho\in\mathscr K$ and every linear $B$ the
coded probability $\bar\rho$ satisfies
\begin{equation}\label{eq:uniform}
           \bDim\,\supp(B_*\bar\rho)\le\dimA BE .
\end{equation}
In fact the approximating supports after projection have
diameter bounded in terms of $B,d$, and can be covered at
radius $r<1$ by $C(B,\alpha)r^{-\alpha}$ balls for each
$\alpha>\dimA BE$. This follows from the Assouad bound for
$BE$ with the common enlargement undone. For fixed $r$ pass
to limiting centers in a compact ball, or use disjoint
positive-mass neighborhoods of separated support points.
The same bound with radius $2r$ follows for the limit. This
is a deterministic closure argument, so no uncountable
intersection of probabilistic full sets is needed.

For the identity map the cell bound in \eqref{eq:uniform} shows
that the digit entropy rate in almost every ergodic component
is at most $s$. Indeed the first $n$ digits and the level-$n$
cell of the coded point determine one another to at most $2^d$
possibilities even for boundary addresses. The conditional word
entropy is $n h$ by \eqref{eq:state}. Use bounded convergence
for upper limits, or the uniform covering bound just proved.
The component rates have mean $s$ by (ii), so almost every one
has rate $s$. Fix one such component. For it the zero-kernel
rate is $s$ by {\hyperref[lem:rate]{Lemma~\ref*{lem:rate}}} and the bounded comparison between
cells and words.

In the absence of rotations each ergodic lift is constant in
its subspace. Use for $\cL$ the countable list of strict kernels
on the fixed component. By {\hyperref[lem:rate]{Lemma~\ref*{lem:rate}}} and
\eqref{eq:uniform}, for every linear map $B$,
\[
 \dimA BE\ge s_{\ker B}=s_J+\rank(\pi_{\ker B}|_J)
                  \ge(s-\dim J)_++\rank(B|_J)
\]
for some $J\in\cL$, by {\hyperref[prop:strict]{Proposition~\ref*{prop:strict}}} and Equation~\eqref{eq:rank-upper}.
For the first inequality one can use the uniform covering
bound on $B_*\bar\rho$ and the linear inverse on the image
identifying $B$ with projection off its kernel. This proves
\cref{th:list}. The proof uses only conditional information in
the state process, with no assertion that its unconditioned
letters have entropy rate $s$.

There is a simultaneous nonlinear conclusion. Use the location
$x_*$ of that same component. Then for every $F$ of class $C^1$
near $\overline E$,
\begin{equation}\label{eq:nonlinear-assouad}
 \dimA F(E)\ge
 \min_{J\in\cL}\{(s-\dim J)_++\rank(DF(x_*)|_J)\}.
\end{equation}
Indeed each state with its marks in the support of the limit
is a limit of node states with $x\to x_*$ and $r\to0$.
Uniformly for $z\in[0,1]^d$,
\[
             \frac{F(x+rz)-F(x)}r\ \longrightarrow\ DF(x_*)z .
\]
Apply the proof of \eqref{eq:uniform} to these rescaled
images of the node measures and use the preceding argument
with $B=DF(x_*)$. It suffices for $F$ to be $C^1$ near $x_*$
and bounded on $E$, since the nodes used are eventually in
that neighborhood. The location can be returned to the original
coordinates by undoing normalization.

\section{Exact thresholds and examples}\label{sec:sharp}

\begin{proof}[Proof of \cref{th:sharp}]
For an exceptional $V$ take a witnessing $L$ from \cref{th:list}.
Write $a=\dim(L\cap V^\perp)$ and $j=\rank(P_V|_L)$, so that
$\dim L=a+j$. The expression in \eqref{eq:list} becomes
\[
                    (s-a-j)_++j=\max(j,s-a).
\]
Being strictly below $u$, or at most $u$, is equivalent to
$a\ge p$ and $j\le k-q$ with $p,q$ from the respective row.
In particular $p\le d-k$ is necessary. For a feasible row
fix for each $L$ a subspace $L'$ of dimension $p+k-q$, nested
with $L$ in the appropriate order. On enlarging $L$ the
intersection cannot shrink. On restricting $L$ to $L'$ the
intersection loses at most $a+j-(p+k-q)\le a-p$ dimensions.
Thus $V\in\Sigma_{p,q}(L')$.

For an $r$-plane $L'$ with $r=p+k-q$, stratify by
$b=\dim(L'\cap V^\perp)\ge p$. To specify the $(d-k)$-plane
$V^\perp$, first choose its intersection with $L'$, then its
orthogonal projection to $(L')^\perp$, and finally a graph
map from this projection to $L'$ modulo the intersection.
On Grassmannian charts these are smooth parameters with
smooth inverse. The stratum dimension is
\begin{align*}
 b(r-b)+(d-k-b)(d-r-(d-k-b))+(d-k-b)(r-b)
      = k(d-k)-b(k-r+b).
\end{align*}
At $b=p$ the stratum is nonempty by the dimensional restrictions
and has dimension $k(d-k)-pq$. Later nonempty strata have no
larger dimension. The chart formula and countable stability
give both bounds.

For sharpness set $r=p+k-q$ and $j=k-q$. Fix an $r$-plane $L$.
When $r\ge s$ take an $s$-Ahlfors regular compact subset of $L$.
Use a cube of integral dimension and, if necessary, a separated
two-map Cantor set of dimension the fractional part on a further
axis, with their product measure. For $s=0$ use a singleton.
When $r<s$, the two rounding rules both give $0<s-r<1$.
Take a closed ball in $L$ times a separated Cantor set of
dimension $s-r$ on one perpendicular line. These sets are
$s$-Ahlfors regular by the product ball comparisons. A two-map
Cantor set of dimension $b\in(0,1)$ here uses ratio $2^{-1/b}$
at the endpoints of the unit interval with equal weights, so
regularity follows by comparing a ball to cylinders of comparable
length.

For every $V\in\Sigma_{p,q}(L)$ the image of $L$ has dimension
at most $j$. In the product case project the result further
perpendicularly off $P_VL$. The extra factor there is a
similarity image of the one-dimensional Cantor set or a point.
The full image is contained in the product of this factor with
a bounded ball in $P_VL$. Product covers give dimension at most
$j+(s-r)_+=\max(j,s-p)$ in both cases. This uses the single
perpendicular line, since general Lipschitz projections can
increase Assouad dimension. By the rounding rules the bound
is strictly below $u$ or at most $u$, as required. The entire
top stratum is exceptional, attaining \eqref{eq:codim}.
\end{proof}

\section{Distances and configurations for arbitrary sets}\label{sec:distances}

For a finite simple graph $G$ with ordered vertices $1,\ldots,n$,
let $\Delta_G(E)$ be the set of vectors
$(|x_i-x_j|)_{\{i,j\}\in G}$ from tuples in $E^n$, and let $k_i$
be the number of neighbors of $i$ preceding it. Use the Euclidean
norm. Write $\Delta(E)$ for the single-edge case and
$\Delta_y(E)=\{|x-y|:x\in E\}$. In this section
$\varnothing\ne E\subset\R^d$ is bounded and $s=\dimA E$.

\begin{theorem}\label{th:graph}
For every order on the vertices,
\begin{equation}\label{eq:graph}
          \dimA\Delta_G(E)\ \ge\ \sum_{i=1}^n\min(s,k_i).
\end{equation}
In particular $\dimA\Delta(E)\ge\min(s,1)$. The single-edge
bound also holds for every strictly convex norm of class $C^1$
off the origin.
\end{theorem}
\begin{proof}
We may assume $s>0$. Use the fixed component from \cref{sec:tree}.
Let $\rho$ denote its coded state probability, namely the law
of $Y$ given the marked history. For each such state in the
support of the limiting process,
\begin{equation}\label{eq:graph-transfer}
           \bDim\,\Delta_G(\supp\rho)\le\dimA\Delta_G(E).
\end{equation}
Indeed for every approximating node the distances for the
rescaled support are a subset of a scalar enlargement of
$\Delta_G(E)$ in a fixed bounded region. Apply the covering
argument of \eqref{eq:uniform}, using weak convergence of the
finite product probabilities and continuity of the distance
map. Their limiting image has support exactly
$\Delta_G(\supp\rho)$ by compactness. This step uses the common
dilation of \emph{all} vertices.

Conditionally on the marked history take $X_1,\ldots,X_n$
independent with law $\rho$. Almost surely $\rho$ has affine
span $L(\omega)$ with direction $U$ from {\hyperref[lem:fibre]{Lemma~\ref*{lem:fibre}}}
and is exact dimensional of dimension $s$. For a new vertex $i$ with $k_i>0$, write its
previous neighbors as points $y_0,\ldots,y_{k_i-1}$. Let $B$
have rows $y_j-y_0$ for $1\le j<k_i$. For every strict entry
$J\subseteq U$, almost surely
\[
                 \rank(B|_J)=\min(k_i-1,\dim J).
\]
Indeed given $y_0$ and the points already chosen, failure to
increase the rank before this maximum is reached would put the
next point in a proper affine subspace of $L(\omega)$, which
has mass zero by {\hyperref[lem:fibre]{Lemma~\ref*{lem:fibre}}}. Use countability. In
particular the rank calculation does not require absolute
continuity of any projected measure.

The new distances $V_i$ given the history and previous sample
points have exact dimension $\min(s,k_i)$. To see this, apply
the squared-distance calculation of \cref{sec:fibres} to the
linear rows and one new squared distance. The resulting rank
on $J$ is $\min(k_i,\dim J)$, so its contribution is at least
$\min(s,k_i)$ by $s_J+\dim J\ge s$. The reverse bound follows
from the source and target dimensions. The previous points
are permissible as parameters: realize them by independent
uniform random seeds and the history, fix the seeds and apply
the conditional result for a map chosen from the history.
Then integrate over the seeds. This gives the claimed almost
sure conditional assertion for this sampling, without requiring
every conditional probability to work for every external
parameter. With $k_i=0$ use a constant reading. For one edge
with the stated general norm use the $C^1$ scalar conclusion
instead.

Use the product grid on the edge coordinates partitioned into
the vectors $V_i$. In the chain rule for the information of the
edge cells given the history, we can lower bound each contribution
almost surely by
\[
      \Info([V_i]_m\mid\cP,X_1,\ldots,X_{i-1})-o(m).
\]
Indeed the previous edge cells are determined by the preceding
points. Use their conditional prediction as a code given all
those points and apply \eqref{eq:coding} and Borel--Cantelli.
This proves the stated lower bound for the lower local dimension
of the conditional joint edge law. Now use \eqref{eq:graph-transfer}.
\end{proof}

For a complete graph the sum is
$\sum_{j=1}^{n-1}\min(s,j)$. For a tree ordered from a root
it is $(n-1)\min(s,1)$. The proof also works for the tree
with the indicated strictly convex norms on its edges.

\begin{theorem}[Pins]\label{th:pins}
For $0<u\le\min(s,1)$ the centers $y\in\R^d$ with
$\dimA\Delta_y(E)<u$ are contained in countably many affine
subspaces of codimension $\floor{s-u}+1$ through a common point
of $\overline E$. For every $0<u\le1$ the internal exceptional
set
\[
                   \{y\in E:\dimA\Delta_y(E)<u\}
\]
is covered by countably many sets of Assouad dimension strictly
less than $u$. In particular if $\dimP E>1$ some $y\in E$
satisfies $\dimA\Delta_y(E)=1$.
\end{theorem}
\begin{proof}
For $y\ne x_*$ use \eqref{eq:nonlinear-assouad} with
$F(x)=|x-y|$. An exceptional reading has some $J\in\cL$
with $x_*-y\in J^\perp$ and $\dim J>s-u$. Enlarge the
corresponding affine subspaces to the indicated dimension
if necessary. The point $x_*$ itself can always be included.

Let $Z$ be the internal exceptional set. If it is empty or
$\dimA Z<u$ we are done. Otherwise the first conclusion for
$Z$ covers it by countably many proper affine subspaces,
since for each $y\in Z$ one has
$\dimA\Delta_y(Z)\le\dimA\Delta_y(E)<u$.
Repeat inside each affine subspace for the corresponding
intersection with $Z$. The ambient dimension decreases until
the stopping condition holds, so we get a countable cover
as asserted. Packing dimension is countably stable and bounded
by Assouad dimension.
\end{proof}

One can also prove the internal assertion directly by grouping
the pins according to a common rational covering exponent below
$u$ and a common integer bound for the covering constant.
For any such piece, the rescaled nodes of its own tree obey
that pinned bound at every point of each node support. It
persists at all points of the support of each limiting state
by taking convergent pins and using the covering argument of
\eqref{eq:uniform}, with a fixed enlargement of the covering
radii and outer balls. The typical conditional pin calculation
in \cref{th:graph} therefore bounds the Assouad dimension of
the piece by the chosen exponent. This argument works also for
the norms allowed there.

\begin{remark}\label{rem:unbounded}
With the all-radii definition of Assouad dimension, the linear
bounds of \cref{th:list,th:sharp}, the configuration bound
\eqref{eq:graph} and the internal pin assertion hold even for
unbounded sets. In \eqref{eq:tree} maximize the number of
descendants over all dyadic cubes of side $2^j$, $j\in\Z$,
and map the chosen cube to the unit cube before reading the
digits. Submultiplicativity, the two covering comparisons,
the state construction and transfer all apply unchanged.
Omit the location and side marks and use the uniform-constant
proof for internal pins. The common location used for external
pins in \cref{th:pins} concerns bounded sets.
\end{remark}

\subsection{One choice of anchors for every finite graph}\label{subsec:anchors}

There is a stronger endpoint statement for internal pins.
For any nonempty $E\subset\R^d$ put
\[
              b(E)=\sup\{\dimA S:\ S\text{ qualifies in }E\},
\]
where a qualifying piece is a nonempty bounded subset $S$ of
$E$ which cannot be covered by countably many proper affine
subspaces of $\aff S$.
Here a singleton is admissible. We have
\begin{equation}\label{eq:b}
                     \dimP E\le b(E)\le\dimA E .
\end{equation}
Indeed split $E$ into bounded sets. Whenever a piece admits
a cover as excluded above, intersect it with all the subspaces
of such a cover, keeping nonempty intersections. Each split
decreases ambient affine dimension and the process ends after
at most $d$ rounds. Use countable stability of packing dimension.

\begin{theorem}[Simultaneous anchors]\label{th:anchors}
Suppose $b=b(E)>0$. One can choose infinitely many distinct
points of $E$ with the following property. Take any finite
subset as fixed vertices of any finite simple graph and order
the remaining vertices, which range over $E$. Record the joint
edge lengths, with $k_i$ the number of earlier neighbors of
free vertex $i$, counting all its fixed neighbors as earlier.
Then the set of readings has Assouad dimension at least
\[
                      \sum_{i\ {\rm free}}\min(b,k_i).
\]
In particular for any $k$ of the selected points the vector
of $k$ distances from a single variable point of $E$ has image
of Assouad dimension at least $\min(b,k)$.
\end{theorem}

\begin{proof}
Take qualifying pieces $S_n$ of positive Assouad dimensions
$s_n\to b$. They may repeat. Pass to a subsequence on which
the affine spaces $V_n=\aff S_n$ have the same dimension and
their directions converge. Discard initial terms so the
orthogonal projectors of any two directions differ in norm by
less than one. Projection of $\dir V_1$ onto each $\dir V_n$
is then onto, since the restriction has trivial kernel.

For each piece use the construction of \cref{sec:tree} in its
ambient $V_n$, giving a point $x_n\in\overline{S_n}$, a fixed
ergodic component, and countably many strict subspaces
$J\subseteq\dir V_n$. Write $U_n$ for its ordinary conditional
span direction. This direction is constant by ergodicity
and absence of rotations, has dimension at least $s_n$, and
is one of the strict subspaces by {\hyperref[lem:fibre]{Lemma~\ref*{lem:fibre}}}.

Choose anchors $y_j$ in $S_1$, different from all $x_n$ and
each other. Require that for every $n$, every listed $J$, and
every finite subset of $k$ anchors, the rows
\begin{equation}\label{eq:anchor-directions}
                 (x_n-y_j)|_J
\end{equation}
have rank $\min(k,\dim J)$, identifying vectors with linear
functionals. This is possible inductively: for any earlier
subset of fewer than $\dim J$ independent rows, failure to
increase the rank excludes only a proper affine subspace in
$V_1$, by the surjectivity just proved. There are countably
many exclusions and $S_1$ is a qualifying piece.

Fix $n$ and a graph with its chosen anchors and order.
Pass to a state in the selected component of $S_n$. On the
rescaled nodes converging to that state, the moving-to-moving
edges give ordinary rescaled distances as in
\eqref{eq:graph-transfer}. For each fixed-to-moving edge,
subtract the distance of the node origin to the anchor, then
divide by the same node side length. The limit is the linear
reading on the new moving point with row
$(x_n-y_j)/|x_n-y_j|$ restricted to $\dir V_n$, by the proof
of \eqref{eq:nonlinear-assouad}. Edges between fixed anchors
can be ignored. Thus the upper box dimension of the support
of this joint limiting reading is bounded by the Assouad
dimension of the specified pinned graph set. We have translated
its coordinates separately but dilated all of them equally.

Use independent samples from the coded state, as in
\cref{th:graph}. At a new vertex with only fixed earlier neighbors
the reading is linear, of rank $\min(k_i,\dim J)$ on every
strict $J$ by \eqref{eq:anchor-directions}. Otherwise use one
earlier free neighbor as the reference for squared distances
to the earlier free neighbors. Their differences give linear
rows in addition to the fixed-anchor rows. At every step before
full rank on $J$, the next sampled neighbor avoids the proper
affine subspace causing a failed rank increase, conditional on
the reference and earlier points. Thus the combined linear
rank on $J$ is $\min(k_i-1,\dim J)$. One squared distance
gives the last possible rank as in \eqref{eq:one}. The resulting
conditional image dimension is $\min(s_n,k_i)$ in either case.
The information argument of \cref{th:graph} gives the sum over
free vertices. Send $n$ to infinity, keeping all anchors fixed.
\end{proof}

Consequently every nonempty $E$ has a single pin with distance
set of Assouad dimension at least $\min(1,\dimP E)$, including
the endpoint $\dimP E=1$. In fact the exceptional set
$Z=\{y\in E:\dimA\Delta_y(E)<u\}$ for $0<u\le1$, if nonempty,
satisfies $b(Z)<u$. Otherwise \cref{th:anchors} applied to $Z$
would produce a point of $Z$ with distance dimension at least
$u$ already from $Z$. By \eqref{eq:b}, $\dimP Z<u$, and the
splitting proof gives a countable cover with a common bound
strictly below $u$ on the dimensions.

\subsection{Sharp dimension of the external pin set}\label{subsec:external}

Let $E$ be bounded and nonempty. For $0<u\le\min(s,1)$ write
$Z_{<u}(E)=\{y\in\R^d:\dimA\Delta_y(E)<u\}$ and use $Z_{\le u}$
for the closed threshold.

\begin{theorem}\label{th:external}
Use one of the following choices:
\[
\begin{array}{c|c|c}
Z&\text{range}&p\\ \hline
Z_{<u}&0<u\le\min(s,1)&\floor{s-u}+1\\
Z_{\le u}&0\le u\le s,\quad u<1&\ceil{s-u}
\end{array}
\]
If $p=d$ the set is empty. If $p<d$ it is contained in countably
many affine $(d-p)$-planes through a common point. Both its
Hausdorff and packing dimension bounds $d-p$ are attained
by a compact countable $E$ for each $d,s,u$ in the indicated
range. For the closed inequality at $u=1$ the entire space
qualifies.
\end{theorem}

\begin{proof}
For the closed inequality with $u<1$ use precisely the same
derivative test as in \cref{th:pins}. The witnessing row has
rank zero on $J$ and $\dim J\ge s-u$. In both rows, $p=d$
is excluded by
\begin{equation}\label{eq:polar}
                   s\le d-1+\dimA\Delta_y(E)
                       \qquad(y\in\R^d).
\end{equation}
Indeed, in a ball $B(x,R)$ the radial coordinate about $y$
is contained in an interval of length $2R$. Cover this coordinate
by intervals of radius $r<R$, using any admissible exponent for
$\Delta_y(E)$. For each interval the corresponding spherical
shell in $B(x,R)$ costs $O_d((R/r)^{d-1})$ balls of radius
$O(r)$. If $|x-y|\le 2R$ cover the whole sphere of radius
$O(R)$. Otherwise cover its cap of angular diameter
$O(R/|x-y|)$ at angular mesh $r/|x-y|$. These estimates follow
from finitely many Lipschitz charts on the unit sphere, and
are immediate in dimension one. This proves \eqref{eq:polar}.

For sharpness take $p<d$, put $a=\min(p,s)$, $b=s-a$, and
decompose $\R^d=N\oplus A$ orthogonally with $\dim N=p$.
Fix a unit $e\in A$. Take compact Ahlfors regular sets
$X\subset N$ and $B\subset[1,2]$ of dimensions $a,b$
respectively, using singletons at dimension zero. Put
$\delta_n=2^{-n}$ and take finite maximal $\delta_n$-separated
subsets $X_n,B_n$. The following construction uses a second
scale to distinguish points of $X_n$ \emph{before} the quadratic
term of the distance can be seen.

Choose any injection $\ell_n:X_n\to\{2^{-i}:i\ge1\}$. Its
range has uniform exponent $\epsilon$ for every $\epsilon>0$
by geometric spacing: an interval of radius $R$ meets boundedly
many values above $4R$, then $O(1+\log(R/r))$ values down to
$r$, and the rest fit in one ball. Write $c_n>0$ for its minimum
gap, taking $c_n=1$ for a singleton. Put $\rho_n=\delta_n^2$
and choose $t_n>0$ with
$t_{n+1}/t_n\to0$ and $t_n/(\rho_n c_n)\to0$. Set
\[
 E=\{0\}\cup\bigcup_{n\ge1}
   \{ t_n(x+(v+\rho_n\ell_n(x))e):x\in X_n,\ v\in B_n\}.
\]
Its rescaled clusters are uniformly bi-Lipschitz to $X_n\times B_n$
for large $n$ and tend in Hausdorff distance to $X\times B$.
The former follows since the perturbation is $o(\delta_n)$.
The clusters lie at radii comparable to $t_n$. Thus $E$ is
compact and has Assouad dimension $s$, by the uniform covers
and the radial summation proved in \cref{sec:badpins} below.

Take any $y\in A$ with $\alpha=\langle y,e\rangle\ne0$.
Up to translation and scaling, its squared distance on cluster
$n$ is
\[
    v+\rho_n\ell_n(x)
       -\frac{t_n}{2\alpha}\big(|x|^2+(v+\rho_n\ell_n(x))^2\big).
\]
For distinct first values the differences are uniformly
comparable to $|v-v'|$, and for equal first values to
$\rho_n|\ell_n(x)-\ell_n(x')|$, for all sufficiently large $n$.
Thus the family has every exponent greater than $b$: at scales
above $\delta_n$ use the first values, at smaller scales use
the separated groups with a fixed first value. For a window
crossing $\delta_n$ multiply the costs on either side of that
scale. Passing from squared distances to distances preserves
these estimates up to fixed factors since $y\ne0$. The distances
lie at distances comparable to $t_n$ from $|y|$ because $v\ge1$.
Radial summation gives $\dimA\Delta_y(E)\le b$. In fact equality
holds, as the normalized scalar clusters converge to $B$.
Since $b<u$ or $b\le u$ in the respective rows, a relatively
open part of $A$ is exceptional. This proves sharpness.
\end{proof}

\section{A compact set with no full internal pin}\label{sec:badpins}

We contrast \cref{th:graph} with the fixed-center assertion one
might try to deduce from it.

\begin{theorem}\label{th:bad}
For $d\ge2$ and every $1\le s<d$ there is a compact countable
set $E\subset\Q^d$ with $\dimA E=s$ and
\begin{equation}\label{eq:rational}
          \dimA\Delta_y(E)<1\qquad
            \left(y\in\bigcup_{v\in\Z^d}\R v\right).
\end{equation}
Alternatively for any $0<\beta<1$ one can take a compact
perfect set $E$ on those same lines, with $\dimA E=s$ and
$\dimH E=\dimP E=\beta$, satisfying \eqref{eq:rational}.
In both cases every internal pin fails. The deficit in
\eqref{eq:rational} may depend on $y$.
\end{theorem}

\begin{proof}
We give a direct construction independent of the countability
theorem. Say a family has uniform exponent $\alpha$ if the
Assouad covering bound with exponent $\alpha$ holds with a
common constant.

\paragraph{A digit tree with sparse rational readings.}
Choose an integer $b$ sufficiently large that $b>4d+12$ and
$b^{d-1}(b-2d-5)>b^s$. We construct a compact $s$-Ahlfors
regular $K\subset[0,1]^d$ with
\begin{equation}\label{eq:sparse}
          \dimA\{v\cdot x:x\in K\}<1
                \qquad(0\ne v\in\Z^d).
\end{equation}
Enumerate the nonzero integer vectors by indices $m\ge1$.
Assign to vector $m$ the digit positions $\ell\ge1$ divisible
by $2^{m-1}$ but not by $2^m$. These are disjoint arithmetic
progressions. For its vector $v$, fix an integer $k$ with
$c=b^{-k}\|v\|_\infty\in[b^{-3},b^{-2})$.
At each assigned step $\ell\ge k$, consider the currently
chosen base-$b$ prefix point $x_\ell$ through digit $\ell$,
with later digits set to zero. Require
\[
            \dist(b^{\ell-k}v\cdot x_\ell,\Z)>(d+1)c .
\]
For each prefix through $\ell-1$ and each choice of the new
digits except one maximizing $|v_j|$, varying the last digit
gives a progression of spacing $c$ and span less than $1/b$.
It meets the forbidden neighborhood of at most one integer,
excluding at most $2d+3$ digits. The subsequent tail changes
the tested quantity by at most $dc$. Thus for every final
point $x$, at all sufficiently large $n$ in a fixed progression
depending only on $v$,
\[
                         \dist(b^n v\cdot x,\Z)\ge c .
\]
Within each $b$-adic interval of level $n$ one entire fixed-depth
descendant at the left end is then missed. Choose a step $h$
in levels which is a multiple of the progression period and has
$b^{-h}<c$. Along this coarser progression each interval has at
most $b^h-1$ occupied descendants $h$ levels later. Comparing
arbitrary radii with these levels, including the bounded first
range, gives \eqref{eq:sparse} with exponent
$h^{-1}\log_b(b^h-1)<1$.

At every step more than $b^s$ children per parent are available.
Retain the same number for all parents at that step, using
$\floor{b^s}$ or $\ceil{b^s}$. Choose the counts to make their
product through $n$ comparable to $b^{ns}$ uniformly. For
distinct counts take the larger one $\floor{n\theta}$ times
through $n$, with $\theta$ giving the required convex combination
of the log counts. The resulting compact set is $s$-regular:
each cylinder has mass comparable to $b^{-ns}$ for equal
splitting, a ball at this scale meets boundedly many closed
cubes, and every point has a descendant cube of comparable
size in the ball. Boundary codings do not affect these bounds.

Let $D_n$ be the finite set of prefix points at level $n$.
It has mesh separation at least $b^{-n}$ and converges to $K$
in Hausdorff distance with error at most $\sqrt d\,b^{-n}$.
The family $D_n$ has uniform exponent $s$. For each fixed
nonzero rational row $v$, the sets $vD_n$ have a uniform
exponent $\alpha_v<1$ by \eqref{eq:sparse}, since their distinct
values are separated by at least $c_v b^{-n}$ for a constant
$c_v>0$, and they are at Hausdorff distance $O_v(b^{-n})$ from
$vK$. In both assertions, transfer covers from the limiting
set above the mesh scale, enlarging balls by a constant factor.
At the mesh scale each enlarged ball meets only boundedly many
distinct points, and no further cost is required at smaller
scales. The zero row can be included with exponent zero.

\paragraph{Two covering observations.}
First, a fixed number of ordered scalar readings $q_j$ of
finite sets, with ranges of bounded diameter, may be combined
as follows. Suppose each range family has uniform exponent
$\alpha>0$, and its distinct values have separation at least
$\delta_n>0$. Give the readings positive weights $w_{j,n}$
decreasing with $j$, where
$w_{j+1,n}=o(\delta_n w_{j,n})$. Suppose two distinct points
are separated by some reading, and that their distance in
the image under consideration is comparable to
$w_{j,n}|q_j(x)-q_j(x')|$ at the first differing reading,
with fixed comparison constants. Then the images have
uniform exponent $\alpha$.

Here is a covering verification by induction on the number
of readings. Ignore finitely many initial sets and rescale to
$w_{1,n}=1$. The groups of fixed first value have diameter
$o(\delta_n)$ and mutual distances comparable to the differences
of their first values. If $r\ge\delta_n$, a cover of the first
values at radius comparable to $r$ gives a cover at cost
$O((R/r)^\alpha)$ inside a ball of radius $R>r$, allowing
bounded refinement for fixed factors in radii in the real line.
If $r<\delta_n\le R$, there are at most
$O((R/\delta_n)^\alpha)$ relevant first values by their separation
and covering bound. Each group costs $O((\delta_n/r)^\alpha)$
by induction on its remaining readings. If $R<\delta_n$, only
boundedly many groups occur and we apply induction at $R,r$.
With one group and no remaining readings there is just one point.
All image spaces used here are subsets of the line.

Second, suppose bounded sets $C_n$ have uniform exponent
$\alpha>0$ and are at distances in $[a_n/2,2a_n]$ from a point
$o$, with $a_n>0$ and $a_{n+1}/a_n\to0$. Then their union
with $o$ has exponent $\alpha$. Discard finitely many terms,
which can be treated separately. A ball of radius $R$ meets at
most one set with $a_n>10R$ by the radial separation. For
$r<a_n\le10R$ sum the costs $O((a_n/r)^\alpha)$ as a geometric
series, and cover the rest at bounded cost. This argument
also works in the ambient Euclidean space.

\paragraph{The clusters and their distance expansions.}
Put
\[
 t_n=b^{-n^2},\qquad
 h_n=\sum_{j=1}^d t_n^{3^{j-1}}e_j,\qquad
 \eta_n=t_n^{3^d},\qquad
 E=\{0\}\cup\bigcup_{n\ge1}(h_n+\eta_n D_n).
\]
All points are rational, and the sole possible accumulation
point is zero, which is included. The second covering
observation at radii $t_n$ gives $\dimA E\le s$. For the
reverse inequality take the rescaled clusters $D_n$ tending
to $K$. A uniform exponent less than $s$ would pass to an
upper box bound of that exponent for $K$, a contradiction.

Fix $y$ on any of the lines in \eqref{eq:rational}. On a cluster the squared distance from $y$,
after subtracting $|h_n-y|^2$ and dividing by $2\eta_n$, is
\begin{equation}\label{eq:digitsquare}
     -y\cdot x+\sum_{j=1}^d t_n^{3^{j-1}}x_j
                       +\tfrac12\eta_n|x|^2,\qquad x\in D_n .
\end{equation}
Take as readings the first row, a scalar multiple of an integer
row, and then each coordinate.
Their common separation bound is $c_y b^{-n}$ for distinct
values of any one reading, shrinking $c_y>0$ if necessary.
Every later term, including the quadratic remainder, is smaller
in oscillation than half the least nonzero gap at the preceding
reading for large $n$, even when all the later terms are
combined. This follows from $t_n b^n\to0$. Thus the first
covering observation applies with a common exponent
$\alpha_y\in(0,1)$ dominating the finitely many row exponents.
Resolving ties here is necessary, since a small perturbation
of a projection with repeated values can increase dimension
at finer resolutions.

Passing from squared distance to distance on each cluster
costs a similarity and bounded bi-Lipschitz constants uniformly
in large $n$, since the distances there are uniformly comparable
to $|h_n-y|\gg\eta_n$. Finally the distance from the cluster
of readings to $|y|$ is asymptotic, uniformly on the cluster,
to a positive constant times $t_n$ or $t_n^2$. For $y=0$
this follows from $|h_n|\sim t_n$. Otherwise
\[
              |h_n-y|^2-|y|^2=-2y_1t_n+t_n^2+O_y(t_n^3),
\]
and division by $|h_n-y|+|y|$ proves the claim. The second
covering observation concludes \eqref{eq:rational}.

\paragraph{Perfect sets and simultaneous lines of pins.}
Fix a compact $\beta$-regular Cantor set $C\subset[0,1]$
containing zero. Replace each cluster point $a=h_n+\eta_n x$
by the radial copy
\[
                    \{(1+\eta_n^3 z)a:z\in C\}.
\]
The union with the origin is compact, has no isolated points,
and has Hausdorff and packing dimensions $\beta$. Its points
are still on lines in \eqref{eq:rational}. The old set is
contained in it. In the source, the individual copy diameters
are $O(t_n\eta_n^3)$, negligible compared with the minimum
spacing $\eta_n b^{-n}$. In each fixed pinned reading the
old distinct points within one sufficiently late cluster
have distance values separated by at least
\[
               c'_y\eta_n t_n^{3^{d-1}} b^{-n}.
\]
Indeed use \eqref{eq:digitsquare} at the last possible
differing coordinate and the uniform upper bound on the
distances to pass from their squares. This gap again dominates
$t_n\eta_n^3$. In either case we may attach uniformly covered
pieces below the separation scale without increasing the
exponent past the maximum of the two exponents. The proof is
exactly the split at $\delta_n$ in the first covering
observation with the last singletons replaced by those pieces.

For completeness the distances of points in any individual
line copy admit a uniform exponent $\beta$, even near a
critical point. Up to similarities and restricting to the two
sides of the closest point on the line, the map is
$g(t)=\sqrt{c+t^2}$ on $t\ge0$ for some $c\ge0$. On any
preimage interval $[p,q]$ of an interval of length $2R$, with
$p<q$, the Lipschitz constant is at most
\[
       \frac{q}{g(q)}
       \le 2\,\frac{g(q)-g(p)}{q-p}\le\frac{4R}{q-p}.
\]
Use covers at mesh comparable to $r(q-p)/R$ in that interval.
This handles the finite initial clusters as well. Summing the
late clusters as before gives the asserted dimensions.

In fact, writing $p=\floor s$, one may work in just a
$(p+1)$-plane for either example and embed it in $\R^d$.
Projection of an ambient center onto this plane changes
distances by $t\mapsto\sqrt{c+t^2}$ with $c\ge0$, which as
just proved does not raise Assouad dimension. The exceptional
set then contains the union of a dense family of $(d-p)$-planes
through zero. Thus the sharp upper bound at $u=1$ is attained
together with failure at every internal pin.
\end{proof}

\end{document}